\documentclass[12pt,a4paper,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,cite}
\usepackage{enumitem}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning}

\definecolor{oiOrange}{HTML}{E69F00}
\definecolor{oiSky}{HTML}{56B4E9}
\definecolor{oiGreen}{HTML}{009E73}
\definecolor{oiBlue}{HTML}{0072B2}
\definecolor{oiVermil}{HTML}{D55E00}
\definecolor{oiPurple}{HTML}{CC79A7}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\let\ge\geqslant
\let\le\leqslant
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\dt}{\partial_t}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Lop}{\mathcal L}
\newcommand{\Nop}{\mathcal N}
\newcommand{\Fop}{\mathcal F}
\newcommand{\Pop}{\mathcal P}
\newcommand{\Dat}{\mathfrak D}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ipE}[2]{\langle #1,#2\rangle_{\mathcal E}}
\allowdisplaybreaks
\title[Short-time failure of uniform H\"older stability for 3D ideal MHD]{%
Short-Time Failure of Uniform H\"older Stability for 3D Free-Boundary
Incompressible Ideal MHD near a Rotating Equilibrium}

\author{Chengchun Hao}
\address{State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems
Science, Chinese Academy of Sciences, Beijing 100190, China
\and
School of Mathematical Sciences, University of Chinese Academy of Sciences, Beijing 100049, China}
\email{hcc@amss.ac.cn}
\date{}


\begin{document}

\begin{abstract}
For the three-dimensional free-boundary incompressible ideal MHD equations on
the solid torus $\Omega=\D\times S^1_L$, we analyze local dependence on initial
data near the rotating equilibrium $u_0=x^\perp$, $H_0=b\,x^\perp$ with
$\beta=b^2\in(0,1)$, which violates the Taylor sign condition nondegenerately.
Let $X^s=H^s(\Omega)^3\times H^s(\Omega)^3\times H^s(\Gamma)$ for velocity,
magnetic field, and boundary displacement. For every integer $\mu_0\ge3$, real
$s\in[2,\mu_0]$, $\alpha\in(\tfrac12,1]$, and nonnegative angular mode $m$, we
construct real smooth data satisfying the nonlinear divergence and
magnetic-tangency constraints exactly:
$w_0^{\delta,k}=\delta\varphi_k+\varrho^{\delta,k}$, where $\varphi_k$ is a
normalized growing eigenmode of axial wavenumber $k$ and $\varrho^{\delta,k}$
obeys a $k$-uniform quadratic bound. No constants $\rho>0$ and $C_{\rm H}<\infty$
ensure that every such datum with $\norm{w_0}_{X^{\mu_0}}\le\rho$ admits a
classical solution on any fixed interval $[0,t_0]$ satisfying
\[
 \sup_{0\le t\le t_0}\norm{w(t)}_{X^s}
 \le C_{\rm H}\norm{w_0}_{X^{\mu_0}}^\alpha.
\]
The failure persists on shrinking intervals $t_k=Mk^{-1/2}\log k\to0$, and on
$t_k=\omega_kk^{-1/2}\to0$ with $\omega_k\to\infty$ when $(\alpha,s)=(1,\mu_0)$.
The proof combines a frequency-uniform Piola--Neumann compatibility correction,
an adjoint eigenmode projection built from the $\pi$-rotation symmetry, an
$X^2\to X^0$ quadratic estimate, and the scaling $\delta=k^{-N}$. At $\alpha=1$,
a compactness linearization limit yields sharp fixed-$k$ lower bounds. Neither
nonlinear local existence nor uniqueness is assumed.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The model}

Let $\D=\{(x_1,x_2)\in\R^2 : r<1\}$ be the unit disk, where
$r=(x_1^2+x_2^2)^{1/2}$, and let $S^1_L=\R/L\Z$ be the circle of length $L$.
The problem is posed on the periodic cylinder $\Omega:=\D\times S^1_L$, a solid
torus, with $x_3\in S^1_L$ the periodic variable. Write $x_h:=(x_1,x_2,0)$ and
$x_1=r\cos\theta$, $x_2=r\sin\theta$, so that $\theta$ is the polar angle and
$e_r=r^{-1}x_h$, $e_\theta=r^{-1}(-x_2,x_1,0)$, and $e_3=(0,0,1)$ form the
cylindrical frame. The free-boundary problem for the incompressible ideal MHD
equations asks for a domain $\Omega_t\subset\R^3$, divergence-free velocity and
magnetic fields $u$ and $H^{\rm tot}$ (with the factor $\mu_{\rm perm}^{-1/2}$
absorbed into $H^{\rm tot}$, where $\mu_{\rm perm}$ is the magnetic
permeability), and a scalar pressure $p$, such that, with
$P^{\rm tot}:=p+\tfrac12|H^{\rm tot}|^2$ denoting the total pressure,
\begin{align}
	\dt u+u\cdot\nabla u+\nabla P^{\rm tot}&=H^{\rm tot}\cdot\nabla H^{\rm tot} &&\text{in }\Omega_t, \label{eq:mhd-mom}\\
	\dt H^{\rm tot}+u\cdot\nabla H^{\rm tot}&=H^{\rm tot}\cdot\nabla u &&\text{in }\Omega_t, \label{eq:mhd-ind}\\
	\Div u=\Div H^{\rm tot}&=0 &&\text{in }\Omega_t, \\
	\dt\Gamma=u\cdot N,\quad H^{\rm tot}\cdot N&=0,\quad P^{\rm tot}=0
	&&\text{on }\Gamma_t:=\partial\Omega_t. \label{eq:mhd-bc}
\end{align}
Here $N$ denotes the outward unit normal of $\Gamma_t$.

The stationary solution we consider is
\begin{equation}\label{eq:steady0}
	u_0(x)=x^\perp,\qquad H_0(x)=b\,x^\perp,\qquad
	P_0(x)=\tfrac12(1-b^2)\big(r^2-1\big),
\end{equation}
where $x^\perp:=r\,e_\theta=(-x_2,x_1,0)$ is the field of rigid rotation about
the $x_3$-axis, so that $u_0$ rotates with unit angular velocity and $H_0$ is a
toroidal magnetic field of strength $b$. This state solves
\eqref{eq:mhd-mom}--\eqref{eq:mhd-bc} exactly on $\Omega$ and violates the
Taylor sign condition nondegenerately:
$a=-\partial_NP_0=-(1-\beta)<0$ on $\{r=1\}$, where $\beta:=b^2\in(0,1)$.
Since \eqref{eq:mhd-mom}--\eqref{eq:mhd-bc} is invariant under
$H^{\rm tot}\mapsto-H^{\rm tot}$, we take $b>0$ throughout. The reference and
moving domains and the Taylor-sign transition are illustrated in
Figure~\ref{fig:geometry}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
  \node[font=\small\bfseries] at (0,2.38) {(a) Reference $\Omega$};
  \fill[oiSky!12] (0,0) circle (1.3);
  \draw[black, line width=0.9pt] (0,0) circle (1.3);
  \draw[->, oiBlue, line width=1.2pt] (-60:0.62) arc (-60:230:0.62);
  \draw[->, oiGreen, line width=1.2pt, dashdotted] (20:0.98) arc (20:250:0.98);
  \node[font=\small] at (0,0) {$\mathbb D$};
  \node at (0,1.72) {$\Gamma=\{r=1\}$};
  \draw[->, thin, black] (-0.35,1.58) -- (-0.5,1.2);
  \draw[-{Stealth[length=2mm]}, oiBlue, line width=1.2pt] (-1.35,-1.8) -- (-0.72,-1.8);
  \node[right] at (-0.65,-1.8) {$u_0=x^\perp$};
  \draw[-{Stealth[length=2mm]}, oiGreen, line width=1.2pt, dashdotted] (-1.35,-2.24) -- (-0.72,-2.24);
  \node[right] at (-0.65,-2.24) {$H_0=bx^\perp$};

  \draw[->, line width=1pt, black] (1.48,0) -- (3.12,0);
  \node at (2.3,0.28) {$\Phi_h$};
  \node[font=\scriptsize] at (2.3,-0.3) {$(1+\psi)x_h$};

  \node[font=\small\bfseries] at (4.75,2.38) {(b) Moving $\Omega(h)$};
  \node[font=\scriptsize] at (4.75,1.88) {$P^{\rm tot}=0,\ H^{\rm tot}\cdot N=0\ \text{on }\Gamma_t$};
  \draw[dotted, black, line width=0.8pt] (4.75,0) circle (1.3);
  \fill[oiVermil!10, shift={(4.75,0)}] plot[domain=0:360, samples=150, smooth cycle]
      ({\x}:{1.3+0.14*sin(3*\x)});
  \draw[oiVermil, line width=1.1pt, dashed, shift={(4.75,0)}] plot[domain=0:360, samples=150, smooth cycle]
      ({\x}:{1.3+0.14*sin(3*\x)});
  \draw[->, black, line width=0.9pt] (5.997,0.72) -- (6.48,1.18);
  \node[font=\scriptsize] at (6.6,1.28) {$N$};
  \draw[-{Stealth[length=2mm]}, oiVermil, line width=1.1pt, dashed] (3.4,-1.8) -- (4.03,-1.8);
  \node[right] at (4.1,-1.8) {$\Gamma_t=\{r=1+h(\theta,x_3)\}$};
  \draw[dotted, black, line width=0.8pt] (3.4,-2.24) -- (4.03,-2.24);
  \node[right] at (4.1,-2.24) {reference $r=1$};

  \begin{scope}[shift={(8.2,0)}]
    \node[font=\small\bfseries] at (2.1,2.38) {(c) Taylor sign};
    \fill[oiOrange!12] (0,0) -- (2.6,0) -- (0,-1.2) -- cycle;
    \fill[pattern=north east lines, pattern color=oiOrange!90]
        (0,0) -- (2.6,0) -- (0,-1.2) -- cycle;
    \fill[oiGreen!12] (2.6,0) -- (4.2,0) -- (4.2,0.7385) -- cycle;
    \fill[pattern=dots, pattern color=oiGreen!95]
        (2.6,0) -- (4.2,0) -- (4.2,0.7385) -- cycle;
    \draw[->, black, line width=0.8pt] (0,0) -- (4.45,0) node[below=2pt] {$\beta=b^2$};
    \draw[->, black, line width=0.8pt] (0,-1.3) -- (0,1.32) node[above left] {$a$};
    \node[font=\scriptsize] at (-0.18,-0.2) {$0$};
    \draw[oiBlue, line width=1.3pt] (0,-1.2) -- (4.2,0.7385);
    \draw[fill=white, line width=0.9pt] (2.6,0) circle (0.065);
    \node[font=\scriptsize] at (2.6,-0.25) {$1$};
    \node[font=\scriptsize, align=center] at (0.72,-0.27) {$\beta<1$\\ $a<0$};
    \node[font=\scriptsize] at (3.42,1.0) {$\beta>1:\ a>0$};
    \draw[->, thin] (3.45,0.85) -- (3.7,0.2);
    \node[font=\scriptsize] at (1.05,-1.52) {$a=\beta-1$};
    \draw[->, thin] (1.0,-1.32) -- (0.78,-0.85);
  \end{scope}
\end{tikzpicture}
\caption{Equilibrium geometry, boundary flattening, and the Taylor-sign transition
on the periodic cylinder $\Omega=\mathbb D\times S^1_L$.
(a) Cross-section $\mathbb D$ of the fixed reference domain: the solid circle is $r=1$ and the
solid and dashdotted circular arrows denote the equilibrium velocity $u_0=x^\perp$
and toroidal magnetic field $H_0=bx^\perp$.
(b) Moving cross-section $\Omega(h)=\{r<1+h\}$: the dashed curve is the free boundary
$\Gamma_t=\{r=1+h(\theta,x_3)\}$ with outward normal $N$, and the dotted circle is the
reference boundary $r=1$. The radial map $\Phi_h(x)=(1+\psi(x))x_h+x_3e_3$ sends
$\Omega$ onto $\Omega(h)$, while perturbations pull back by $v=u^{\rm p}\circ\Phi_h$
and $H=H^{\rm p}\circ\Phi_h$.
(c) Taylor coefficient $a=\beta-1=-(1-\beta)$: the hatched triangle marks
$0<\beta<1$ with $a<0$, and the dotted triangle marks $\beta>1$ with $a>0$. The open
circle at $\beta=1$ is the critical Taylor-sign threshold $a=0$.}
\label{fig:geometry}
\end{figure}

\subsection{The problem}

Write $u=u_0+u^{\rm p}$, $H^{\rm tot}=H_0+H^{\rm p}$, $P^{\rm tot}=P_0+P^{\rm p}$,
and $\Gamma_t=\{r=1+h(\theta,x_3,t)\}$. Linearizing
\eqref{eq:mhd-mom}--\eqref{eq:mhd-bc} about \eqref{eq:steady0} gives
\begin{equation}\label{eq:lin}
	\begin{aligned}
		\dt u^{\rm p}+(u_0\cdot\nabla)u^{\rm p}+(u^{\rm p}\cdot\nabla)u_0&=-\nabla P^{\rm p}+(H_0\cdot\nabla)H^{\rm p}
		+(H^{\rm p}\cdot\nabla)H_0,\\
		\dt H^{\rm p}+(u_0\cdot\nabla)H^{\rm p}+(u^{\rm p}\cdot\nabla)H_0&=(H_0\cdot\nabla)u^{\rm p}+(H^{\rm p}\cdot\nabla)u_0,\\
		\Div u^{\rm p}=\Div H^{\rm p}&=0.
	\end{aligned}
\end{equation}
Fix an integer $\mu_0\ge3$. By \cite{PartI}, for each fixed angular index
$m\ge0$ and all sufficiently large axial wavenumbers $k$, the linearized
problem \eqref{eq:lin} admits an eigenvalue $\lambda_k$ with
$\operatorname{Re}\lambda_k=\sqrt{(1-\beta)k}(1+O(k^{-1}))$.

\subsection{Main results}\label{s:results}

In pulled-back coordinates on the fixed cylinder $\Omega$ with boundary
$\Gamma:=\partial\Omega=\{r=1\}$, we write $w=(v,H,h)$ for the perturbation
triple and measure it in the Sobolev space
\[
X^s:=H^s(\Omega)^3\times H^s(\Omega)^3\times H^s(\Gamma)
\]
for real $s\ge0$ (defined via complex interpolation between consecutive integer
orders; see Section~\ref{ss:spaces}). Let $\Dat\subset X^{\mu_0}$ denote the
class of initial data satisfying the exact divergence-free and
magnetic-tangency constraints on the moving domain, and let $\varphi_k$ be a
real growing eigenmode of \eqref{eq:lin} at axial wavenumber $k$, normalized so
that $\norm{\varphi_k}_{X^{\mu_0}}=1$. For each fixed $m\in\Z_{\ge0}$, we
construct a threshold $k_0=k_0(\beta,m)\ge1$ and a \emph{frequency-uniform}
amplitude radius $\delta_0=\delta_0(\beta,m,L,\mu_0,\phi)>0$ (independent of
$k$) giving a family
\[
\Dat_m=\Dat_m(\beta,m,L,\mu_0,\phi):=\bigl\{w_0^{\delta,k} : k\in\tfrac{2\pi}{L}\Z,\ k\ge k_0,\ 0<\delta\le\delta_0\bigr\}\subset\Dat
\]
of real, smooth, exactly compatible initial data of the form
$w_0^{\delta,k}=\delta\varphi_k+\varrho^{\delta,k}$, where the nonlinear
compatibility remainder obeys the $k$-uniform bounds
\[
\norm{\varrho^{\delta,k}}_{X^{\mu_0}}\le C\,\delta^2 k^{1-\mu_0},
\qquad
\norm{\varrho^{\delta,k}}_{X^0}\le C\,\delta^2 k^{1-2\mu_0}
\]
with $C$ independent of $k$ and $\delta$ (Lemma~\ref{lem:data}).

For $\alpha\in(\tfrac12,1]$ and real $s\in[2,\mu_0]$, define the
breakdown-time coefficient
\begin{equation}\label{eq:Mstar}
	M_*(\alpha,s,\mu_0,\beta):=
	\frac{1}{\sqrt{1-\beta}}\biggl(
	\mu_0-s+(1-\alpha)\,\frac{\mu_0-\tfrac12}{2\alpha-1}\biggr)\ge0,
\end{equation}
which vanishes if and only if $\alpha=1$ and $s=\mu_0$.

\begin{theorem}[Failure of uniform H\"older estimates]\label{thm:main}
	Fix an integer $\mu_0\ge3$ and the cutoff $\phi$ of
	Section~\ref{ss:pullback}. Let $0<\beta<1$, $m\in\Z_{\ge0}$, let $s$ be a
	real number with $2\le s\le\mu_0$, and let $\alpha\in(\tfrac12,1]$.
	Classical solutions are understood in the sense of
	Definition~\ref{def:classical}, including the bound
	$\sup_t\norm{h(t)}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$; if a datum admits
	no such classical solution on the interval under consideration, the
	corresponding estimate \eqref{eq:Holder} or \eqref{eq:Holder-short} fails
	automatically for that datum.
	\begin{enumerate}[label={\rm (\roman*)}]
		\item \emph{Fixed time interval.} For every $t_0>0$, there are \emph{no}
		constants $\rho>0$ and $C_{\mathrm{H}}<\infty$ such that every
		$w_0\in\Dat_m$ with $\norm{w_0}_{X^{\mu_0}}\le\rho$ admits at least one
		classical solution $w$ on $[0,t_0]$ satisfying
		\begin{equation}\label{eq:Holder}
			\sup_{0\le t\le t_0}\norm{w(t)}_{X^s}\le C_{\mathrm{H}}\,\norm{w_0}_{X^{\mu_0}}^\alpha.
		\end{equation}
		\item \emph{Shrinking time intervals.} Let $t_k\to0$ be defined by
		\[
		t_k:=\begin{cases}
			M\,k^{-1/2}\log k & \text{for any } M>M_*(\alpha,s,\mu_0,\beta),
			\ \text{if } (\alpha,s)\ne(1,\mu_0),\\[2pt]
			\omega_k\,k^{-1/2} & \text{for any sequence } \omega_k\to+\infty
			\text{ with } \omega_k=o(k^{1/2}),\ \text{if } (\alpha,s)=(1,\mu_0).
		\end{cases}
		\]
		Then there are \emph{no} constants $\rho>0$ and $C_{\mathrm{H}}<\infty$
		such that every $w_0^{\delta,k}\in\Dat_m$ with
		$\norm{w_0^{\delta,k}}_{X^{\mu_0}}\le\rho$ admits a classical solution $w$
		on $[0,t_k]$ satisfying
		\begin{equation}\label{eq:Holder-short}
			\sup_{0\le t\le t_k}\norm{w(t)}_{X^s}
			\le C_{\mathrm{H}}\,\norm{w_0^{\delta,k}}_{X^{\mu_0}}^\alpha.
		\end{equation}
	\end{enumerate}
\end{theorem}

The theorem is formulated on the explicitly constructed class $\Dat_m$ and
couples the amplitude $\delta=k^{-N}$ with the axial frequency $k\to\infty$
directly, using the $k$-uniform compatibility bound of Lemma~\ref{lem:data}
and an explicit adjoint eigenmode projection (Lemma~\ref{lem:adjoint}). For
every $s>\mu_0$, \eqref{eq:Holder}--\eqref{eq:Holder-short} fail on $\Dat_m$:
for $w_0\in X^s$ this follows from the failure at $s=\mu_0$ by monotonicity
of Sobolev norms, while for $w_0\notin X^s$ the left-hand side is infinite
already at $t=0$ whereas the right-hand side is finite, for every
$\alpha\in(\tfrac12,1]$. The conclusion is a failure of the uniform H\"older estimate on
$\Dat_m$, not nonexistence of a classical solution for any individual datum.

\begin{corollary}[No local H\"older selection at the equilibrium]\label{cor:nolip}
	Fix the parameters of Theorem~\ref{thm:main} and $t_0>0$. For every $\rho>0$
	and $C_{\mathrm{H}}<\infty$, there is no map
	\[
	S\colon\{0\}\cup\bigl(\Dat_m\cap\{\norm{w_0}_{X^{\mu_0}}\le\rho\}\bigr)
	\longrightarrow C([0,t_0];X^s)
	\]
	that selects classical solutions, satisfies $S(0)=0$, and obeys
	\[
	\norm{S(w_0)-S(0)}_{C([0,t_0];X^s)}\le C_{\mathrm{H}}\norm{w_0}_{X^{\mu_0}}^\alpha.
	\]
	Consequently, for every $\rho>0$ and $C_{\mathrm{H}}<\infty$, no solution
	selection defined on
	$\{0\}\cup(\Dat\cap\{\norm{w_0}_{X^{\mu_0}}\le\rho\})$ that takes the
	stationary solution at zero data can be locally $\alpha$-H\"older continuous
	at the equilibrium with H\"older constant $C_{\mathrm{H}}$ for any
	$\alpha\in(\tfrac12,1]$ (in particular, none can be locally Lipschitz or
	Fr\'echet differentiable at $w_0=0$) in these norms.
\end{corollary}

At the Lipschitz endpoint $\alpha=1$, a compactness-based linearization limit
at fixed wavenumber yields full convergence of the rescaled solutions and the
sharp growth constant without loss of a multiplicative factor.

\begin{corollary}[Sharp quantitative lower bound at fixed $k$ for $\alpha=1$]\label{cor:quant}
	Fix $\mu_0\ge3$, $0<\beta<1$, $m\in\Z_{\ge0}$, $t_0>0$, and a real number
	$s\in[2,\mu_0]$. Fix $k\ge k_0$, let $\delta_n\downarrow0$, and let $w_n$ be
	classical solutions on $[0,t_0]$ with data $w_0^{\delta_n,k}\in\Dat_m$. If
	$\sup_{0\le t\le t_0}\norm{w_n(t)}_{X^s}\le M\delta_n$ for some $M<\infty$
	and all $n$, then $w_n/\delta_n\to u_k$ in $C([0,t_0];X^\sigma)$ for every
	real $\sigma<s$, and
	\[
	M\ \ge\ e^{(\operatorname{Re}\lambda_k)t_0}\norm{\varphi_k}_{X^s}
	\ \ge\ c_s\,k^{s-\mu_0}e^{(\operatorname{Re}\lambda_k)t_0},
	\qquad\text{and}\quad M\ \ge\ e^{(\operatorname{Re}\lambda_k)t_0}
	\ \text{ if } s=\mu_0,
	\]
	for a constant $c_s>0$ independent of $k$ and $t_0$.
\end{corollary}

\begin{remark}[Scope, the $\alpha=\tfrac12$ barrier, anisotropic spaces, and the $\beta=1$ threshold]\label{rem:scope}\mbox{}
	\begin{enumerate}[label={\rm (\roman*)},leftmargin=*]
		\item \emph{Why $\alpha>\tfrac12$ and $s\ge2$.} Since the pulled-back nonlinearity
		$\Fop(w)$ is quadratic in $w$, an assumed bound
		$\norm{w(t)}_{X^2}\le C_{\mathrm{H}}\delta^\alpha$ controls the nonlinear
		remainder by $O(\delta^{2\alpha})$. Along the adjoint eigenmode projection,
		the linear signal is of order $\delta k^{-\mu_0}$, so the linear growth
		dominates the unconditioned nonlinear error on a polynomial scale
		$\delta=k^{-N}$ precisely when $2\alpha>1$, i.e., $\alpha\in(\tfrac12,1]$.
		Likewise, $s=2$ is the natural integer threshold at which the nonlinear
		pressure difference $\nabla_g\check P[w]-\nabla\Pop[w]$ and transport terms
		obey an exact quadratic estimate in $X^0$.
		Breaking past $\alpha\le\tfrac12$ to reach $C^0$ Hadamard ill-posedness
		typically requires either a nonlinear bootstrap based on local
		well-posedness (as in fixed-boundary or viscous/compressible instability
		arguments \cite{GS,Gr,HG,GT}) or a nonlinear convexity/Lyapunov functional
		\cite{Ebin88,HL20}; in the present 3D free-boundary ideal MHD setting, no
		Sobolev local existence is available in the unstable regime.
		\item \emph{Anisotropic free-boundary norms.} Well-posedness theories for
		free-boundary Euler and ideal MHD frequently pair bulk regularity
		$H^{s_1}(\Omega)$ with shifted surface regularity $H^{s_2}(\Gamma)$ (for
		instance $s_2=s_1\pm\tfrac12$ \cite{SZ08,HL14,GuWang,IPTT}).
		Theorem~\ref{thm:main} and Corollaries~\ref{cor:nolip}--\ref{cor:quant}
		extend immediately to
		$X^{s_1,s_2}:=H^{s_1}(\Omega)^3\times H^{s_1}(\Omega)^3\times H^{s_2}(\Gamma)$
		for any real $s_1,s_2\in[2,\mu_0]$: indeed,
		$\norm{w}_{X^2}\le C_{s_1,s_2}\norm{w}_{X^{s_1,s_2}}$ and Lemma~\ref{lem:adjoint}(v)
		applied componentwise yields
		$\abs{\ipE{w}{\psi_k^*}}\le C k^{-\min(s_1,s_2)}\norm{w}_{X^{s_1,s_2}}$,
		so \eqref{eq:Holder}--\eqref{eq:Holder-short} fail with $s$ replaced by
		$\min(s_1,s_2)$ in \eqref{eq:Mstar}.
		\item \emph{The critical Taylor-sign threshold $\beta=1$.} At
		\eqref{eq:steady0}, the Taylor coefficient is $a=-(1-\beta)$. For
		$0<\beta<1$, centrifugal destabilization overcomes toroidal magnetic pinch,
		giving $a<0$ and high-frequency growth
		$\operatorname{Re}\lambda_k\sim\sqrt{(1-\beta)k}$. At $\beta=1$, $a=0$ is
		critical, while for $\beta>1$ one has $a>0$ (stabilizing Taylor sign
		condition), corresponding to the stable regime studied in
		\cite{HL14,GuWang,IPTT}.
	\end{enumerate}
\end{remark}

\subsection{Relation to previous work and contribution}

\emph{Linear spectral theory.}
The companion work \cite{PartI} analyzes the linearized problem at the
rotating equilibrium \eqref{eq:steady0}. In particular, it analyzes the instability of such rotating
magnetized equilibria (compare the classical Kruskal--Schwarzschild
analysis of toroidal magnetic fields \cite{KS54}) and
establishes the existence and asymptotics of growing roots of the dispersion
relation, together with the associated eigenmode estimates. The present paper
takes those spectral conclusions as input; it does not claim a new linear
dispersion relation or a new construction of the growing linear eigenmodes.
Its purpose is to determine what this high-frequency linear growth implies for
the nonlinear free-boundary problem under exact geometric constraints.

\emph{Stable free-boundary regimes and plasma--vacuum interfaces.}
The sign of the Taylor coefficient at \eqref{eq:steady0} is
$a=-(1-\beta)<0$, opposite to the stabilizing Taylor-sign regime in the
free-surface Euler theory \cite{Taylor50,Wu99,Lindblad05,CS07,SZ08,SZ11,IPTTeuler}.
For incompressible free-boundary MHD, a priori estimates and local
well-posedness results are available under suitable stability hypotheses
\cite{HL14,GuWang,IPTT}. Plasma--vacuum interface problems involve a different
boundary coupling and use non-collinearity or related stability conditions
\cite{SWZ,ST13,ST14}; the compressible zero-pressure problem treated in
\cite{TW} also assumes a stability condition. These results provide the
stable-regime context, but their hypotheses do not apply to the rotating
equilibrium considered here. The three-dimensional result \cite{HY26} treats
domains diffeomorphic to the closed ball and does not address the solid-torus
geometry and axial-mode mechanism studied here.

\emph{Nonlinear ill-posedness for ideal MHD.}
Ebin established ill-posedness phenomena for free-boundary perfect fluids and
for the Rayleigh--Taylor and Helmholtz problems \cite{Ebin87,Ebin88}. For
incompressible ideal MHD, Hao and Luo \cite{HL20} proved ill-posedness for the
two-dimensional free-boundary problem. The present work addresses a
three-dimensional periodic-cylinder (solid-torus) geometry and uses high axial
frequencies while keeping the angular mode fixed, so both the instability
mechanism and the nonlinear constraint problem are genuinely
three-dimensional. The two-dimensional plasma--vacuum analysis in
\cite{LiuLuo} concerns a distinct interface setting and has no axial
dependence. At $\beta=0$ (outside the standing assumption $0<\beta<1$), the
axisymmetric class reduces to a rotating free-boundary Euler problem; this
connection is recorded in Section~\ref{s:reduction} and is not used in the
main theorem.

\emph{What is new in the nonlinear argument.}
Standard nonlinear instability bootstraps \cite{GS,Gr,HG} rely on local
well-posedness and nonlinear energy estimates to track a perturbed solution up
to $O(1)$ amplitude; in compressible inviscid Rayleigh--Taylor instability
\cite{GT}, a linearization-limit strategy tests hypothetical nonlinear bounds
against high-frequency linear modes. In the present 3D incompressible
free-boundary MHD problem, two obstructions arise: (a) a linear eigenmode does
not satisfy the exact nonlinear divergence and moving-boundary magnetic
tangency constraints, and (b) passing to $\delta\downarrow0$ at fixed $k$ can
only probe Lipschitz ($\alpha=1$) dependence on a fixed time interval.

The present proof overcomes both obstructions in three steps. First, using the
single-mode structure of the boundary elevation and elementary pointwise
derivative bounds, we prove that the Piola--Neumann nonlinear compatibility
correction satisfies a \emph{frequency-uniform} estimate
$\norm{\varrho^{\delta,k}}_{X^{\mu_0}}\le C\delta^2 k^{1-\mu_0}$ (and
$\norm{\varrho^{\delta,k}}_{X^0}\le C\delta^2 k^{1-2\mu_0}$) on a uniform
amplitude interval $0<\delta\le\delta_0$ independent of $k$. Second, exploiting
the $\pi$-rotation symmetry $\mathcal R=\operatorname{diag}(1,-1,-1)$ of the
solid torus, we construct an explicit coordinate-free \emph{adjoint eigenmode}
$\psi_k^*$ of the linearized operator in the weighted energy pairing
$\ipE{\cdot}{\cdot}$, verify that its pairing with the growing eigenmode has
no cancellation ($\ipE{\Theta_k}{\psi_k^*}=2(1-\beta)\norm{h^{(k)}}_{L^2(\Gamma)}^2+O(k^{-1/2})$),
and exploit $x_3$-periodicity to gain a factor $k^{-s}$ against $X^s$. Third,
combining the exact scalar ODE for $y(t)=\ipE{w(t)}{\psi_k^*}$ with the
endpoint $X^2\to X^0$ variational quadratic estimate and coupling
$\delta=k^{-N}$ as $k\to\infty$ rules out all uniform $\alpha$-H\"older bounds
for $\alpha\in(\tfrac12,1]$, even on shrinking time intervals
$t_k\to0$, without assuming nonlinear uniqueness, differentiability, or a
pre-existing solution map. At $\alpha=1$, the endpoint $X^2\to X^0$ estimate
also suffices (via interpolation and weak lower semicontinuity) to establish
the compactness-based linearization limit for all real $s\ge2$ and the sharp
fixed-$k$ lower bound of Corollary~\ref{cor:quant}.

\subsection{Notation}

We write $x=(x_1,x_2,x_3)$ for the physical variable, $x_h:=(x_1,x_2,0)$, and
$r=|x_h|=(x_1^2+x_2^2)^{1/2}$. The letter $J$ denotes the matrix
$Jv=(-v_2,v_1,0)$, which is also the Jacobian of the rigid-rotation field
$x^\perp$; we write $x^\perp$ explicitly whenever the field is meant. We denote
by $\partial_\theta:=x^\perp\cdot\nabla$ the azimuthal derivative, taken
componentwise on vector fields, and by $\partial_r$ and $\partial_3$ the
derivatives in $r$ and $x_3$. In particular, $\partial_\theta$ is the full
Cartesian derivative of a vector field (including the rotation of the frame),
so $(\partial_\theta-J)w=0$ for an axisymmetric field whose cylindrical frame
components are $\theta$-independent. The pairing $\ip{\cdot}{\cdot}$ denotes
the $L^2(\Omega)$ inner product, conjugate-linear in the second variable, and
$\ip{\cdot}{\cdot}_\Gamma$ its restriction to $\Gamma$; we also use the
weighted energy pairing
\[
\ipE{(v,H,h)}{(\tilde v,\tilde H,\tilde h)}
:=\ip{v}{\tilde v}+\ip{H}{\tilde H}+(1-\beta)\ip{h}{\tilde h}_\Gamma.
\]
We write $\Delta$ for the flat Laplacian, $I$ for the identity matrix, $dS$
for the surface measure, and $f\asymp g$ to mean $cf\le g\le Cf$ with constants
independent of $k$.

Initial data are written $w_0=(v^0,H^0,h^0)$, with superscripts, reserving
$H_0=b\,x^\perp$ for the background magnetic field. The axial wavenumber is
$k\in\frac{2\pi}{L}\Z$, and the angular number is $m\in\Z$; all statements are
made for $m\ge0$, the modes with $m<0$ being complex conjugates. Constants may
depend on the fixed parameters $\beta$, $m$, $L$, $\mu_0$, and $\phi$ without
explicit mention; dependence on $s$, $\alpha$, or $t_0$ is indicated when
relevant, and constants are always independent of $k$ and $\delta$ unless
explicitly stated otherwise. The main symbols are summarized in
Table~\ref{tab:symbols}.

\begin{table}[!htbp]
	\caption{Symbols used throughout the paper.}
	\label{tab:symbols}
	\renewcommand{\arraystretch}{1.15}
	\begin{tabular}{ll}
		\hline
		Symbol & Meaning \\
		\hline
		$\Omega$, $\Gamma$ & $\D\times S^1_L$ and its boundary $\{r=1\}$ \\
		$x^\perp$, $J$ & field of rigid rotation, its Jacobian $Jv=(-v_2,v_1,0)$ \\
		$\partial_\theta$, $\Pi_{\ell,j}$ & azimuthal derivative, isotypic projection \\
		$\mathcal R$, $\mathcal S$ & $\pi$-rotation $\operatorname{diag}(1,-1,-1)$, conjugate-linear involution \\
		$\beta$, $b$, $a$ & $b^2$, magnetic strength, Taylor coefficient $-(1-\beta)$ \\
		$w=(v,H,h)$ & velocity, magnetic perturbation, elevation (pulled back) \\
		$\Phi_h$, $\psi$, $G$, $J_h$ & flattening, lifted elevation, its Jacobian, its determinant \\
		$D_h$, $\nabla_g$, $\Div_g$ & pulled-back radial derivative, gradient, and divergence \\
		$\mathbb P_h$, $\mathcal M_h$ & Piola transform $J_hG^{-1}$, its inverse $J_h^{-1}G$ \\
		$A$ & pulled-back metric coefficients $J_hG^{-1}G^{-\mathsf T}$ \\
		$K(w)$ & unnormalized boundary normal velocity flux on $\Gamma$ \eqref{eq:K} \\
		$\Lop$, $\Fop$, $\Nop$ & linearized operator, quadratic remainder, $\Nop=\Lop+\Fop$ \\
		$\Pop[w]$, $\check P[w]$ & linear and nonlinear pressures \\
		$X^s$, $\Dat$, $\ipE{\cdot}{\cdot}$ & Sobolev space of $w$, compatible data class, energy pairing \\
		$\lambda_k$, $\varphi_k$, $\psi_k^*$ & growing eigenvalue, normalized eigenmode, adjoint eigenmode \\
		\hline
	\end{tabular}
\end{table}

\section{Setting}\label{s:setting}

\subsection{Domain, group action, and equilibrium}

Let $\Omega=\D\times S^1_L$, write $\T_L:=S^1_L$, and let
$\Gamma=\partial\Omega=\{r=1\}$. Write $x^\perp=(-x_2,x_1,0)$ and put
\[
\partial_\theta:=x^\perp\cdot\nabla\ \text{(componentwise on vector fields)},\qquad
J:=\begin{pmatrix}0&-1&0\\1&0&0\\0&0&0\end{pmatrix},
\]
so that $Jv=(-v_2,v_1,0)$. Since $\Div x^\perp=0$ in $\Omega$ and
$x^\perp\cdot N=0$ on $\Gamma$, the operator $\partial_\theta$ is skew-adjoint on
$L^2(\Omega)$ and on $L^2(\Gamma)$, $J$ is antisymmetric, and $\partial_\theta$
commutes with $J$.

The group $\mathcal G=SO(2)\times\T_L$ acts on vector fields by
$(T_{\alpha,c}V)(x)=R_\alpha V(R_{-\alpha}x-ce_3)$ and on scalar functions on
$\Omega$ or $\Gamma$ by $(T_{\alpha,c}f)(x)=f(R_{-\alpha}x-ce_3)$, where
$R_\alpha$ is the rotation by $\alpha$ about the $x_3$-axis. For
$(\ell,j)\in\Z\times\frac{2\pi}{L}\Z$, let
\[
\Pi_{\ell,j}:=\frac{1}{2\pi L}\int_0^{2\pi}\!\!\int_0^L
e^{i\ell\alpha+ijc}\,T_{\alpha,c}\,dc\,d\alpha
\]
be the projection onto the isotypic component $(\ell,j)$. On frame components
$(e_r,e_\theta,e_3)$, it is the Fourier projection onto $e^{i\ell\theta+ijx_3}$;
in particular, differentiating $T_{\alpha,0}V=e^{-i\ell\alpha}V$ at $\alpha=0$
shows that $(\partial_\theta-J)V=i\ell V$ for every vector field $V$ in the
isotypic component $(\ell,j)$, while $\partial_\theta f=i\ell f$ for scalars
and $\partial_3=ij$ on both scalars and vector fields.

The equilibrium is that of \eqref{eq:steady0}: $u_0=x^\perp$, $H_0=b\,x^\perp$,
$P_0=\tfrac12(1-\beta)(r^2-1)$, with $\beta=b^2\in(0,1)$. It is
$\mathcal G$-invariant.

\subsection{The linearized problem and the operator \texorpdfstring{$\Lop$}{L}}

For perturbations $(v,H,P,h)$, linearizing
\eqref{eq:mhd-mom}--\eqref{eq:mhd-bc} about \eqref{eq:steady0} in the rest frame
and in Cartesian components (using $(v\cdot\nabla)u_0=Jv$, $(H\cdot\nabla)u_0=JH$,
$(v\cdot\nabla)H_0=bJv$, and $(H\cdot\nabla)H_0=bJH$) yields
\begin{align}
	\dt v+\partial_\theta v+Jv+\nabla P &= b\,\partial_\theta H+bJH,
	&&\Div v=0 &&\text{in }\Omega,\label{eq:lin-mom}\\
	\dt H+\partial_\theta H+bJv &= b\,\partial_\theta v+JH,
	&&\Div H=0 &&\text{in }\Omega,\label{eq:lin-ind}\\
	\partial_t h+\partial_\theta h = v\cdot e_r,\quad
	P&=-(1-\beta)h, &&H\cdot e_r=b\,\partial_\theta h
	&&\text{on }\Gamma.\label{eq:lin-bc}
\end{align}
The corotating form used in \cite{PartI} is obtained by the shift
$\Lambda=\lambda+im$, which leaves $\operatorname{Re}\lambda$ unchanged.

\emph{The operator $\Lop$.} For $w=(v,H,h)$, let $P=\Pop[w]$ solve
\begin{equation}\label{eq:Plin}
	\Delta P=-\Div\bigl(\partial_\theta v+Jv-b\,\partial_\theta H-bJH\bigr)
	\ \text{ in }\Omega,\qquad P|_\Gamma=-(1-\beta)h,
\end{equation}
and set
\begin{equation}\label{eq:lin-op}
	\Lop w:=\Bigl(-\partial_\theta v-Jv-\nabla\Pop[w]+b\,\partial_\theta H+bJH,\ \
	-\partial_\theta H-bJv+b\,\partial_\theta v+JH,\ \
	(v\cdot e_r)|_\Gamma-\partial_\theta h\Bigr).
\end{equation}
With this choice, the divergence of the first component of $\Lop w$ vanishes for
every $w$, so $\partial_t(\Div v)=0$ along the linear flow. Moreover, $\Lop$
commutes with every $T_{\alpha,c}$, and hence with every $\Pi_{\ell,j}$, because
$\Pop[w]$ is equivariant by uniqueness for the Dirichlet problem \eqref{eq:Plin}.

\subsection{The pulled-back nonlinear problem}\label{ss:pullback}

Write $x_h:=(x_1,x_2,0)$; the field $x_h\cdot\nabla=r\partial_r$ is smooth on
$\overline\Omega$. Fix $\phi\in C^\infty([0,1])$ with $0\le\phi\le1$, $\phi=0$ on
$[0,\tfrac14]$, and $\phi=1$ on $[\tfrac12,1]$, and put
$\chi:=(r\phi)'=\phi+r\phi'$; both $\phi$ and $\chi$ vanish near the axis.
Set $\eta_\phi:=\bigl(2(1+\norm{\chi}_{L^\infty})\bigr)^{-1}\in(0,\tfrac14]$.
For a function $g$ on $\Gamma$, let
\[
(Eg)(x):=\phi(r)\,g(\theta(x),x_3),\qquad
(E_\chi g)(x):=\chi(r)\,g(\theta(x),x_3),
\]
which are well defined on $\overline\Omega$ because the cutoffs vanish near the
axis. Set
\[
\psi:=Eh,\qquad \Phi_h(x):=(1+\psi(x))\,x_h+x_3e_3,\qquad
G:=D\Phi_h,\qquad J_h:=\det G.
\]
Differentiating $\Phi_h$ along $x^\perp\cdot\nabla$ and along $x_h\cdot\nabla$
gives the exact identities
\begin{equation}\label{eq:Gid}
	G\,x^\perp=(1+\psi)\,x^\perp+(\partial_\theta\psi)\,x_h,\qquad
	G\,x_h=(1+E_\chi h)\,x_h.
\end{equation}
Consequently, with
\[
D_h:=(1+E_\chi h)^{-1}\,x_h\cdot\nabla,
\]
one has $(G^{-1}x_h)\cdot\nabla=D_h$ and
$G^{-1}\bigl((1+\psi)x^\perp\bigr)=x^\perp-(\partial_\theta\psi)\,G^{-1}x_h$.

\emph{Unknowns.} Let $u^{\rm p}:=u-u_0$, $H^{\rm p}:=H^{\rm tot}-H_0$, and
$P^{\rm p}:=P^{\rm tot}-P_0$ be the perturbations of velocity, magnetic field,
and total pressure on the moving domain $\Omega(h)=\{r<1+h\}$. Put
\[
v:=u^{\rm p}\circ\Phi_h,\qquad H:=H^{\rm p}\circ\Phi_h,\qquad
\check P:=P^{\rm p}\circ\Phi_h,\qquad w:=(v,H,h),
\]
in Cartesian components. For a vector field $f$, write
$(f\cdot\nabla_g)V:=\bigl((G^{-1}f)\cdot\nabla\bigr)V$,
$\nabla_g:=G^{-\mathsf T}\nabla$, and $\Div_gf:=\tr(G^{-1}\nabla f)$, and let
\begin{equation}\label{eq:K}
	K(w):=\Bigl(v\cdot e_r-\frac{\partial_\theta h}{1+h}\,v\cdot e_\theta
	-\partial_3h\,v_3\Bigr)\Big|_\Gamma.
\end{equation}

\emph{The system.} The free-boundary problem becomes
\begin{equation}\label{eq:NL}
	\partial_tw=\Nop(w),\qquad \Nop(w)=\Lop w+\Fop(w),
\end{equation}
with
\begin{align}
	\Nop_v(w)&=-\partial_\theta v-Jv+b\,\partial_\theta H+bJH+E(K)\,D_hv
	-b(\partial_\theta\psi)\,D_hH\notag\\
	&\quad-(v\cdot\nabla_g)v+(H\cdot\nabla_g)H-\nabla_g\check P[w],\label{eq:Nv}\\
	\Nop_H(w)&=-\partial_\theta H-bJv+b\,\partial_\theta v+JH+E(K)\,D_hH
	-b(\partial_\theta\psi)\,D_hv\notag\\
	&\quad-(v\cdot\nabla_g)H+(H\cdot\nabla_g)v,\label{eq:NH}\\
	\Nop_h(w)&=-\partial_\theta h+K(w).\label{eq:Nh}
\end{align}
The pressure $\check P[w]$ solves
\begin{equation}\label{eq:Pcheck}
	\partial_i\bigl(A^{ij}\partial_j\check P\bigr)=-J_h\,\Div_gB(w)
	\ \text{ in }\Omega,\qquad
	\check P\big|_\Gamma=-(1-\beta)\bigl(h+\tfrac12h^2\bigr),
\end{equation}
where $A:=J_hG^{-1}G^{-\mathsf T}$ and
\begin{equation}\label{eq:Bw}
	B(w):=\partial_\theta v+Jv-b\,\partial_\theta H-bJH
	-(\partial_\theta\psi)\,D_hv+b(\partial_\theta\psi)\,D_hH
	+(v\cdot\nabla_g)v-(H\cdot\nabla_g)H.
\end{equation}
The divergence constraints read $\Div_gv=\Div_gH=0$, and the magnetic tangency
condition is
\begin{equation}\label{eq:tangency}
	(\mathbb P_hH)\cdot e_r=b\,(1+h)\,\partial_\theta h\quad\text{on }\Gamma,
	\qquad \mathbb P_hf:=J_hG^{-1}f.
\end{equation}
Hence
\begin{align}
	\Fop_v&=E(K)\,D_hv-b(\partial_\theta\psi)\,D_hH-(v\cdot\nabla_g)v+(H\cdot\nabla_g)H
	-\bigl(\nabla_g\check P[w]-\nabla\Pop[w]\bigr),\label{eq:Fv}\\
	\Fop_H&=E(K)\,D_hH-b(\partial_\theta\psi)\,D_hv-(v\cdot\nabla_g)H+(H\cdot\nabla_g)v,\label{eq:FH}\\
	\Fop_h&=K(w)-(v\cdot e_r)|_\Gamma.\label{eq:Fh}
\end{align}

\begin{remark}[Derivation of \eqref{eq:Nv}--\eqref{eq:Pcheck}]\label{rem:derivation}
	Write the perturbation equations on $\Omega(h)$. The bulk terms cancel
	pointwise because $(u_0,H_0,P_0)$ solves the momentum and induction equations
	throughout $\R^3$, with $\nabla u_0=J$ and $\nabla H_0=bJ$ constant. The pressure
	boundary condition is imposed separately on $\Gamma_t$. Composing
	with $\Phi_h$ and using the chain rule
	$\partial_t(f\circ\Phi_h)=(\partial_tf)\circ\Phi_h+(\partial_t\psi)\,D_h(f\circ\Phi_h)$,
	valid since $\partial_t\Phi_h=(\partial_t\psi)\,x_h$, we obtain from
	\eqref{eq:Gid} and $u_0\circ\Phi_h=(1+\psi)x^\perp$,
	$H_0\circ\Phi_h=b(1+\psi)x^\perp$ that
	\begin{equation}\label{eq:transport-identity}
		\bigl((u_0\cdot\nabla)u^{\rm p}\bigr)\circ\Phi_h=\partial_\theta v-(\partial_\theta\psi)\,D_hv,
		\qquad
		\bigl((H_0\cdot\nabla)u^{\rm p}\bigr)\circ\Phi_h=b\,\partial_\theta v-b(\partial_\theta\psi)\,D_hv,
	\end{equation}
	and likewise with $u^{\rm p}$ replaced by $H^{\rm p}$.
	
	For $F=r-1-h$, one has $u_0\cdot\nabla F=-\partial_\theta h$ on $\Gamma_t$, so
	the kinematic condition reads $\partial_th+\partial_\theta h=K(w)$. Since
	$\partial_\theta\psi+\partial_t\psi=E(\partial_\theta h+\partial_th)=E(K)$, the
	base transport and frame transport combine into the single term $E(K)D_h$. For
	the pressure, $\Div\partial_tu^{\rm p}=\partial_t\Div u^{\rm p}=0$ in the
	interior of the moving domain, so $\Delta P^{\rm p}=-\Div(\cdots)$ contains no
	time derivative; pulling back via
	$(\Delta f)\circ\Phi_h=J_h^{-1}\partial_i\bigl(A^{ij}\partial_j(f\circ\Phi_h)\bigr)$
	gives \eqref{eq:Pcheck}. The Dirichlet datum comes from $P^{\rm tot}=0$ on
	$\Gamma_t$ and $P_0|_{r=1+h}=(1-\beta)(h+\tfrac12h^2)$. Because this Dirichlet
	problem is uniquely solvable, every Eulerian classical solution satisfies
	\eqref{eq:NL}.
\end{remark}

\subsection{Spaces, solutions, and data}\label{ss:spaces}

For an integer $s\ge0$, let
\begin{equation}\label{eq:space}
	X^s:=H^s(\Omega)^3\times H^s(\Omega)^3\times H^s(\Gamma)
\end{equation}
with norm
\begin{equation}\label{eq:xsnorm}
	\norm{w}_{X^s}^2:=\sum_{n\le s}\Bigl(\norm{\nabla^nv}_{L^2}^2+\norm{\nabla^nH}_{L^2}^2
	+\norm{\nabla_\Gamma^nh}_{L^2(\Gamma)}^2\Bigr),
\end{equation}
where $\abs{\nabla^nv}^2$ is the Frobenius norm of the tensor $\nabla^nv$ and
$\nabla_\Gamma=(\partial_\theta,\partial_3)$ on the flat cylinder $\Gamma$.
For non-integer real $s\ge0$, we define $X^s$ as the complex interpolation
Hilbert space $[X^{\lfloor s\rfloor},X^{\lfloor s\rfloor+1}]_{s-\lfloor s\rfloor}$,
whose norm is equivalent to the standard fractional Sobolev product norm on
$H^s(\Omega)^3\times H^s(\Omega)^3\times H^s(\Gamma)$, satisfies
$\norm{w}_{X^{s_1}}\le C_{s_1,s_2}\norm{w}_{X^{s_2}}$ for $0\le s_1\le s_2$
(with constant $1$ when $s_1,s_2$ are integers), and obeys the interpolation
inequality
$\norm{w}_{X^\sigma}\le C\norm{w}_{X^{s_1}}^{1-\theta}\norm{w}_{X^{s_2}}^\theta$
for $\sigma=(1-\theta)s_1+\theta s_2$.

For every real $s\ge0$, this is a Hilbert norm \emph{invariant} under
$\mathcal G$: on integer spaces, $T_{\alpha,c}$ acts on each index of
$\nabla^nv$ by an orthogonal matrix, commutes with $\partial_\theta$ and
$\partial_3$ on scalar functions on $\Gamma$, and preserves the measures; hence
$T_{\alpha,c}$ is unitary on every $X^s$ by interpolation. Isotypic components
are therefore mutually orthogonal in $X^s$, and
$\norm{\operatorname{Re}z}_{X^s}^2=\tfrac12\norm{z}_{X^s}^2$ for any field $z$
lying in a single isotypic component $(m,k)$ with $(m,k)\ne(-m,-k)$ (in
particular, $k\ne0$), since $\bar z$ then lies in $(-m,-k)$.

\begin{definition}[Classical solution; data]\label{def:classical}
	Let $\mu_0\ge3$ be an integer and $T>0$. A \emph{classical solution} on
	$[0,T]$ is a triple
	$w\in C([0,T];X^{\mu_0})\cap C^1([0,T];X^{\mu_0-1})$ with
	$\sup_{0\le t\le T}\norm{h(t)}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$, together
	with its pressure $\check P[w]\in C([0,T];H^{\mu_0}(\Omega))$ solving
	\eqref{eq:Pcheck}, that satisfies \eqref{eq:NL}, the constraints
	$\Div_gv=\Div_gH=0$, and the magnetic tangency condition \eqref{eq:tangency}
	for all $t\in[0,T]$; in particular, $\Gamma_t$ is the radial graph
	$\{r=1+h(\theta,x_3,t)\}$ over $\Gamma$. Since
	$\norm{h}_{L^\infty(\Gamma)}\le\eta_\phi$ implies $1+E_\chi h\ge\tfrac12$ and
	$1+\psi\ge\tfrac12$ (hence $J_h\ge\tfrac14$), this condition ensures that the
	flattening $\Phi_h$ remains a $C^1$ diffeomorphism. The data class $\Dat$
	consists of all $w_0=(v^0,H^0,h^0)\in X^{\mu_0}$ with
	$\norm{h^0}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$ such that, with the Piola
	transform $\mathbb P_h$ of \eqref{eq:tangency} built from $h=h^0$,
	\begin{equation}\label{eq:compat}
		\Div_gv^0=\Div_gH^0=0\ \ \text{in }\Omega,\qquad
		(\mathbb P_{h^0}H^0)\cdot e_r=b\,(1+h^0)\,\partial_\theta h^0\ \ \text{on }\Gamma.
	\end{equation}
	By the Piola identities, \eqref{eq:compat} says exactly that
	$\Div u=\Div H^{\rm tot}=0$ in $\Omega(h^0)$ and $H^{\rm tot}\cdot N=0$ on
	$\Gamma(h^0)$. Neither a boundary condition on $v^0$ nor a datum for
	$\partial_th$ is imposed: $\partial_th$ is given by \eqref{eq:Nh}, and the
	pressure by \eqref{eq:Pcheck}.
\end{definition}

Note that for any $w\in X^{\mu_0}$ ($\mu_0\ge3$) with
$\norm{h}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$, the coefficient matrix
$A=J_hG^{-1}G^{-\mathsf T}\in H^{\mu_0-1}(\Omega)\hookrightarrow C^{0,1/2}(\overline\Omega)$
is uniformly elliptic (Lemma~\ref{lem:structure}(ii)) and
$B(w)\in H^{\mu_0-1}(\Omega)$ (as $H^{\mu_0-1}(\Omega)$ is an algebra for
$\mu_0\ge3$), so \eqref{eq:Pcheck} admits a unique variational solution
$\check P[w]\in H^1(\Omega)$ which in fact belongs to
$H^{\mu_0}(\Omega)\hookrightarrow C^1(\overline\Omega)$ by elliptic regularity
\cite{ADN}.
Conversely, for any classical solution $w=(v,H,h)$ in the sense of
Definition~\ref{def:classical}, $\Phi_h(\cdot,t)$ is a $C^1$ diffeomorphism
from $\overline\Omega$ onto $\overline{\Omega(h(t))}$ with
$\partial_t\Phi_h=(\partial_t\psi)x_h$. Defining $u:=u_0+v\circ\Phi_h^{-1}$,
$H^{\rm tot}:=H_0+H\circ\Phi_h^{-1}$, and
$P^{\rm tot}:=P_0+\check P[w]\circ\Phi_h^{-1}$ reverses the chain rule in
Remark~\ref{rem:derivation} and yields an Eulerian classical solution of
\eqref{eq:mhd-mom}--\eqref{eq:mhd-bc} with free boundary
$\Gamma_t=\{r=1+h(\theta,x_3,t)\}$.

\section{The linear input and adjoint eigenmodes}\label{s:linear}

\begin{lemma}[Linear input]\label{lem:linear}
	Let $0<\beta<1$ and $m\ge0$ be fixed. There is $k_0=k_0(\beta,m)\ge1$ such
	that for every $k\in\frac{2\pi}{L}\Z$ with $k\ge k_0$:
	\begin{enumerate}[label={\rm (\roman*)}]
		\item the linearized problem \eqref{eq:lin-mom}--\eqref{eq:lin-bc} has a
		solution $e^{\lambda_kt}\Theta_k$ (with pressure $e^{\lambda_kt}P^{(k)}$)
		such that $\Theta_k=(u^{(k)},H^{(k)},h^{(k)})$ and $P^{(k)}$ are smooth on
		$\overline\Omega$, including the axis and the periodic direction, and lie in
		the isotypic component $(m,k)$, where
		$\Lambda_k:=\lambda_k+im$ satisfies
		$\Lambda_k=\sqrt{(1-\beta)k}+O(1)$ and
		$\operatorname{Re}\lambda_k=\operatorname{Re}\Lambda_k=\sqrt{(1-\beta)k}\,(1+O(k^{-1}))$;
		\item under the boundary normalization $P^{(k)}|_\Gamma=e^{im\theta}\phi_{k,L}(x_3)$
		with $\phi_{k,L}(x_3):=L^{-1/2}e^{ikx_3}$ (so
		$h^{(k)}=-(1-\beta)^{-1}e^{im\theta}\phi_{k,L}(x_3)$), for every real
		$s\ge0$ there are constants $0<c_s\le C_s<\infty$, independent of $k$, such
		that
		\[
		\norm{u^{(k)}}_{H^s(\Omega)}\asymp k^s,\qquad
		\norm{H^{(k)}}_{H^s(\Omega)}\le C_sk^{-\frac12}\norm{u^{(k)}}_{H^s(\Omega)},
		\qquad \norm{h^{(k)}}_{H^s(\Gamma)}\asymp k^s,
		\]
		and for every $c'\in\mathbb C$ with $|c'|=1$,
		\[
		c_s\,k^s\ \le\ \norm{\operatorname{Re}(c'\Theta_k)}_{X^s}\ \le\ C_s\,k^s.
		\]
	\end{enumerate}
\end{lemma}

\begin{proof}
	Part (i) is \cite[Theorem~4.3 and Theorem~4.5]{PartI}: for $k\ge k_0$, the
	dispersion relation has a root $\Lambda_k$ in the disk
	$|\Lambda-\sqrt{1-\beta}\sqrt k|<\rho_0\sqrt k$ (for a fixed small $\rho_0>0$),
	unique there, with $\Lambda_k=\sqrt{(1-\beta)k}+O(1)$ and
	$\operatorname{Re}\Lambda_k=\sqrt{(1-\beta)k}+O(k^{-1/2})$. The corresponding
	eigenfunction is smooth up to the axis, with pressure
	$P^{(k)}(x)=p^{(k)}(r)e^{im\theta}\phi_{k,L}(x_3)$, where
	$p^{(k)}(r)=I_m(z_kr)/I_m(z_k)$ ($I_m$ being the modified Bessel function of
	order $m$ and $z_k$ the radial wavenumber of the dispersion relation). Shifting
	$\Lambda\mapsto\Lambda-im$ returns the rest-frame frequency
	$\lambda_k=\Lambda_k-im$ without changing the real part, giving a solution of
	\eqref{eq:lin-mom}--\eqref{eq:lin-bc}. Smoothness at the axis follows from
	$I_m(z_kr)e^{im\theta}=(x_1+ix_2)^m\,F(r^2)$ with $F$ entire, together with
	the algebraic velocity--pressure elimination of \cite{PartI}, which expresses
	the horizontal velocity from $\nabla_hP^{(k)}$ via a spatially constant
	invertible $2\times2$ matrix $(a_1I+\kappa J)^{-1}$, the axial velocity as a
	constant multiple of $P^{(k)}$, $H^{(k)}=(ibm/\Lambda_k)u^{(k)}$, and the
	elevation as $h^{(k)}=-(1-\beta)^{-1}e^{im\theta}\phi_{k,L}(x_3)$.
	
	Part (ii) follows from \cite[Lemma~4.15]{PartI}, which gives, under the same
	pressure normalization $p^{(k)}(1)=1$,
	\[
	\norm{u^{(k)}}_{H^s(\Omega)}\asymp k^s,\qquad
	\norm{H^{(k)}}_{H^s(\Omega)}\le C_sk^{-\frac12}\norm{u^{(k)}}_{H^s(\Omega)},
	\qquad \norm{h^{(k)}}_{H^{s+\frac12}(\Gamma)}\asymp k^{s+\frac12}
	\]
	for every real $s\ge0$, with constants independent of $k$. Since
	$h^{(k)}=-(1-\beta)^{-1}e^{im\theta}\phi_{k,L}(x_3)$ is a single Fourier
	mode, $\norm{h^{(k)}}_{H^\tau(\Gamma)}\asymp k^\tau$ for every real
	$\tau\ge0$, and in particular $\norm{h^{(k)}}_{H^s(\Gamma)}\asymp k^s$. The
	three components therefore contribute $\asymp k^{2s}$, $O(k^{2s-1})$, and
	$\asymp k^{2s}$ to $\norm{\Theta_k}_{X^s}^2$. Because $k\ne0$, the conjugate
	$\overline{c'\Theta_k}$ lies in the distinct isotypic component $(-m,-k)$, so
	$\norm{\operatorname{Re}(c'\Theta_k)}_{X^s}^2=\tfrac12\norm{\Theta_k}_{X^s}^2$
	by Section~\ref{ss:spaces}.
\end{proof}
\begin{remark}[Exact external spectral input]\label{rem:spectral-input}
The companion paper \cite{PartI} is a 2026 preprint
(\url{https://arxiv.org/abs/2612.10248}). Its use in this paper is limited to
the following three consequences of Lemma~\ref{lem:linear}, quoted from
\cite[Theorem~4.3, Theorem~4.5, Lemma~4.15]{PartI}; no other spectral
information from \cite{PartI} is used.
\begin{enumerate}[label={\rm (\alph*)}]
	\item $\operatorname{Re}\lambda_k=\sqrt{(1-\beta)k}\,(1+O(k^{-1}))$;
	\item $\Theta_k$ belongs to the single complex isotypic component $(m,k)$,
	so $\operatorname{Re}(c'\Theta_k)$ is the real part of a single mode with
	conjugate in $(-m,-k)$, and
	$\norm{\operatorname{Re}(c'\Theta_k)}_{X^s}\asymp k^s$ for every real
	$s\ge0$, in particular for $0\le s\le\mu_0$, uniformly for $|c'|=1$;
	\item $\Lambda_k=\sqrt{(1-\beta)k}+O(1)$, hence $\Lambda_k\ne0$ for
	$k\ge k_0$.
\end{enumerate}
\end{remark}

\begin{remark}[Normalized eigenmode and exact growth]\label{rem:normalize}
	Fix $|c'|=1$ and put
	\[
	\varphi_k:=\frac{\operatorname{Re}(c'\Theta_k)}{\norm{\operatorname{Re}(c'\Theta_k)}_{X^{\mu_0}}},
	\qquad
	u_k(t):=\frac{\operatorname{Re}(c'e^{\lambda_kt}\Theta_k)}{\norm{\operatorname{Re}(c'\Theta_k)}_{X^{\mu_0}}}.
	\]
	Then $u_k$ is a smooth real solution of \eqref{eq:lin-mom}--\eqref{eq:lin-bc} with
	$u_k(0)=\varphi_k$, $\norm{\varphi_k}_{X^{\mu_0}}=1$, and
	\begin{equation}\label{eq:exactgrowth}
		\norm{u_k(t)}_{X^\sigma}=e^{(\operatorname{Re}\lambda_k)t}\norm{\varphi_k}_{X^\sigma}
		\qquad\text{for every real }\sigma\ge0,\ t\ge0.
	\end{equation}
	Indeed, $z$ and $\bar z$ lie in the distinct isotypic components $(m,k)$ and
	$(-m,-k)$ and are therefore orthogonal in the invariant norm $X^\sigma$, so
	$\norm{\operatorname{Re}z}_{X^\sigma}^2=\tfrac12\norm{z}_{X^\sigma}^2$; apply this
	to $z=c'e^{\lambda_kt}\Theta_k$ and to $z=c'\Theta_k$. By Lemma~\ref{lem:linear}(ii),
	\begin{equation}\label{eq:phiscale}
		c_s\,k^{s-\mu_0}\ \le\ \norm{\varphi_k}_{X^s}\ \le\ C_s\,k^{s-\mu_0}
		\qquad\text{for every real }s\ge0.
	\end{equation}
	Moreover, writing $\varphi_k=(v_k,H_k,h_k)$, the elevation $h_k$ is a single
	trigonometric mode on $\Gamma$,
	\begin{equation}\label{eq:hk-single}
		h_k(\theta,x_3)=a_k\cos(m\theta+kx_3+\gamma_k),\qquad
		|a_k|\asymp k^{-\mu_0},
	\end{equation}
	for real constants $a_k,\gamma_k$.
\end{remark}

\begin{remark}[Which modes are magnetic]\label{rem:magmodes}
	By the induction equation, the magnetic perturbation is algebraic in the
	velocity: for a mode in the isotypic component $(m,k)$ with
	$\Lambda:=\lambda+im\ne0$, the identity $(\partial_\theta-J)V=imV$ turns
	\eqref{eq:lin-ind} into $\Lambda H^{\rm p}=ibm\,u^{\rm p}$, so
	\begin{equation}\label{eq:Hrel}
		H^{\rm p}=\frac{ibm}{\Lambda}\,u^{\rm p}
	\end{equation}
	and $\Div H^{\rm p}=0$ holds automatically. For $b\ne0$ the perturbation is
	hydrodynamic precisely when $m=0$; for $m\ne0$ it is genuinely magnetic, and
	at $b=0$ the relation forces $H^{\rm p}\equiv0$ for every $m$.
\end{remark}

We now construct an explicit adjoint eigenmode of $\Lop$ in the weighted energy
pairing $\ipE{\cdot}{\cdot}$, using only a geometric involution of the solid
torus. Let $\mathcal R:=\operatorname{diag}(1,-1,-1)\in SO(3)$ be the
$\pi$-rotation about the $x_1$-axis, which maps $\Omega$ onto $\Omega$ and
$\Gamma$ onto $\Gamma$ (in cylindrical coordinates,
$\mathcal R(r,\theta,x_3)=(r,-\theta,-x_3)$). Define the conjugate-linear
involution $\mathcal S$ on scalar functions and vector fields by
\begin{equation}\label{eq:Sdef}
	(\mathcal Sf)(x):=\overline{f(\mathcal Rx)},\qquad
	(\mathcal SV)(x):=\mathcal R\,\overline{V(\mathcal Rx)}.
\end{equation}

\begin{lemma}[Adjoint eigenmode and non-cancellation pairing]\label{lem:adjoint}
	Under the assumptions of Lemma~\ref{lem:linear}, after increasing
	$k_0=k_0(\beta,m)\ge1$ if necessary, for every $k\in\frac{2\pi}{L}\Z$ with
	$k\ge k_0$ define
	\begin{equation}\label{eq:adj-def}
		\tilde v_k:=\mathcal Su^{(k)},\qquad
		\tilde P_k:=\mathcal SP^{(k)},\qquad
		\tilde h_k:=\mathcal Sh^{(k)},\qquad
		\tilde H_k:=-\frac{b}{\bar\Lambda_k}(\partial_\theta+J)\tilde v_k,
	\end{equation}
	and $\psi_k^*:=(\tilde v_k,\tilde H_k,\tilde h_k)$. Then:
	\begin{enumerate}[label={\rm (\roman*)}]
		\item $\psi_k^*$ and $\tilde P_k$ are smooth on $\overline\Omega$, lie in
		the isotypic component $(m,k)$, and satisfy $\Div\tilde v_k=0$ in $\Omega$,
		$\tilde h_k=h^{(k)}$, and $\tilde P_k|_\Gamma=-(1-\beta)\tilde h_k$;
		\item for every $w=(v,H,h)\in X^1$,
		\begin{equation}\label{eq:adj-id}
			\ipE{\Lop w}{\psi_k^*}=\lambda_k\,\ipE{w}{\psi_k^*}-\ip{\Div v}{\tilde P_k};
		\end{equation}
		\item there is a constant $C_0<\infty$, independent of $k$, such that
		\begin{equation}\label{eq:adj-norms}
			\norm{\psi_k^*}_{X^0}\le C_0,\qquad
			\norm{\tilde H_k}_{L^2(\Omega)}+\norm{\tilde P_k}_{L^2(\Omega)}\le C_0k^{-1/2};
		\end{equation}
		\item there is a constant $c_1>0$, independent of $k$, such that
		\begin{equation}\label{eq:adj-pair}
			\abs{\ipE{\varphi_k}{\psi_k^*}}\ge c_1\,k^{-\mu_0};
		\end{equation}
		\item for every real $s\ge0$ and every $w\in X^s$,
		\begin{equation}\label{eq:adj-dual}
			\abs{\ipE{w}{\psi_k^*}}\le C_0\,k^{-s}\norm{w}_{X^s}.
		\end{equation}
	\end{enumerate}
\end{lemma}

\begin{proof}
	\emph{Step 1: commutation rules of $\mathcal S$.} Since
	$\mathcal R=\mathcal R^{\mathsf T}=\mathcal R^{-1}$ is orthogonal,
	$\mathcal S$ preserves $C^\infty(\overline\Omega)$ and all $H^s(\Omega)$
	norms. Direct computation gives $\mathcal R x^\perp(\mathcal Rx)=-x^\perp(x)$,
	$\mathcal RJ\mathcal R=-J$, $\mathcal R e_r(\mathcal Rx)=e_r(x)$,
	$\mathcal R R_{-\alpha}\mathcal R=R_\alpha$, and $\mathcal Re_3=-e_3$. Hence,
	on smooth scalars $f$ and vector fields $V$,
	\begin{equation}\label{eq:Scomm}
		\begin{aligned}
			&\partial_\theta(\mathcal Sf)=-\mathcal S(\partial_\theta f),\qquad
			\partial_\theta(\mathcal SV)=-\mathcal S(\partial_\theta V),\qquad
			J(\mathcal SV)=-\mathcal S(JV),\\
			&\nabla(\mathcal Sf)=\mathcal S(\nabla f),\qquad
			\Div(\mathcal SV)=\mathcal S(\Div V),\qquad
			(\mathcal SV)\cdot e_r=\mathcal S(V\cdot e_r),
		\end{aligned}
	\end{equation}
	and $T_{\alpha,c}\circ\mathcal S=\mathcal S\circ T_{-\alpha,-c}$. If $z$ lies
	in the isotypic component $(m,k)$, then $T_{-\alpha,-c}z=e^{im\alpha+ikc}z$,
	so conjugate-linearity of $\mathcal S$ yields
	$T_{\alpha,c}(\mathcal Sz)=e^{-im\alpha-ikc}\mathcal Sz$; thus $\mathcal S$
	maps the isotypic component $(m,k)$ onto itself.
	
	\emph{Step 2: verification of (i) and the adjoint equations.} Since
	$\Theta_k=(u^{(k)},H^{(k)},h^{(k)})$ and $P^{(k)}$ are smooth on
	$\overline\Omega$ and lie in $(m,k)$, so do $\tilde v_k,\tilde P_k,\tilde h_k$,
	and hence $\tilde H_k$. By \eqref{eq:Scomm},
	$\Div\tilde v_k=\mathcal S(\Div u^{(k)})=0$ and
	$\tilde P_k|_\Gamma=-(1-\beta)\tilde h_k$. Since
	$h^{(k)}(\theta,x_3)=-(1-\beta)^{-1}L^{-1/2}e^{im\theta+ikx_3}$ has a real
	prefactor and $\mathcal R(\theta,x_3)=(-\theta,-x_3)$, we have
	$\tilde h_k=\mathcal Sh^{(k)}=h^{(k)}$.
	
	Because $\tilde v_k$ and $\tilde H_k$ lie in $(m,k)$, Section~\ref{s:setting}
	gives $(\partial_\theta-J)\tilde v_k=im\tilde v_k$ and
	$(\partial_\theta-J)\tilde H_k=im\tilde H_k$. Using
	$\bar\Lambda_k=\bar\lambda_k-im$, we verify the three adjoint equations:
	\begin{align}
		\bar\lambda_k\tilde h_k-\partial_\theta\tilde h_k&=\tilde v_k\cdot e_r
		&&\text{on }\Gamma,\label{eq:adj-kin}\\
		\bar\lambda_k\tilde H_k-\partial_\theta\tilde H_k+J\tilde H_k&=-b(\partial_\theta+J)\tilde v_k
		&&\text{in }\Omega,\label{eq:adj-ind}\\
		\bar\lambda_k\tilde v_k-\partial_\theta\tilde v_k-J\tilde v_k+\nabla\tilde P_k
		&=-b(\partial_\theta-J)\tilde H_k
		&&\text{in }\Omega.\label{eq:adj-mom}
	\end{align}
	Equation \eqref{eq:adj-kin} follows directly by applying $\mathcal S$ to
	$\lambda_kh^{(k)}+\partial_\theta h^{(k)}=u^{(k)}\cdot e_r$. Equation
	\eqref{eq:adj-ind} holds by definition of $\tilde H_k$, since its left-hand
	side equals $(\bar\lambda_k-im)\tilde H_k=\bar\Lambda_k\tilde H_k$. For
	\eqref{eq:adj-mom}, applying $\mathcal S$ to the momentum equation
	$\lambda_ku^{(k)}+\partial_\theta u^{(k)}+Ju^{(k)}+\nabla P^{(k)}=b(\partial_\theta+J)H^{(k)}$
	gives
	\[
	\bar\lambda_k\tilde v_k-\partial_\theta\tilde v_k-J\tilde v_k+\nabla\tilde P_k
	=-b(\partial_\theta+J)(\mathcal SH^{(k)}).
	\]
	Applying $\mathcal S$ to the induction equation
	$(\lambda_k+\partial_\theta-J)H^{(k)}=b(\partial_\theta-J)u^{(k)}$ gives
	$\bar\Lambda_k(\mathcal SH^{(k)})=(\bar\lambda_k-\partial_\theta+J)(\mathcal SH^{(k)})=-b(\partial_\theta-J)\tilde v_k$
	(since $\mathcal SH^{(k)}$ lies in the isotypic component $(m,k)$, where
	$\partial_\theta-J=im$).
	Since $\partial_\theta$ and $J$ commute,
	\[
	-b(\partial_\theta+J)(\mathcal SH^{(k)})
	=\frac{b^2}{\bar\Lambda_k}(\partial_\theta+J)(\partial_\theta-J)\tilde v_k
	=\frac{b^2}{\bar\Lambda_k}(\partial_\theta-J)(\partial_\theta+J)\tilde v_k
	=-b(\partial_\theta-J)\tilde H_k,
	\]
	which establishes \eqref{eq:adj-mom}.
	
	\emph{Step 3: proof of (ii).} Let $w=(v,H,h)\in X^1$. By
	\eqref{eq:lin-op} and the skew-adjointness of $\partial_\theta$ and $J$,
	\begin{align*}
		\ip{-\partial_\theta v-Jv+b(\partial_\theta+J)H}{\tilde v_k}
		&=\ip{v}{(\partial_\theta+J)\tilde v_k}+\ip{H}{-b(\partial_\theta+J)\tilde v_k},\\
		\ip{-\partial_\theta H+JH+b(\partial_\theta-J)v}{\tilde H_k}
		&=\ip{H}{(\partial_\theta-J)\tilde H_k}+\ip{v}{-b(\partial_\theta-J)\tilde H_k}.
	\end{align*}
	Since $\Div\tilde v_k=0$ and $\Pop[w]|_\Gamma=-(1-\beta)h$, integrating by
	parts gives
	\[
	\ip{-\nabla\Pop[w]}{\tilde v_k}
	=-\int_\Gamma\Pop[w]\,\overline{\tilde v_k\cdot e_r}\,dS
	=(1-\beta)\ip{h}{\tilde v_k\cdot e_r}_\Gamma.
	\]
	Similarly, since $\tilde P_k|_\Gamma=-(1-\beta)\tilde h_k$,
	\begin{align*}
		(1-\beta)\ip{v\cdot e_r-\partial_\theta h}{\tilde h_k}_\Gamma
		&=-\int_\Gamma (v\cdot e_r)\,\overline{\tilde P_k}\,dS
		+(1-\beta)\ip{h}{\partial_\theta\tilde h_k}_\Gamma\\
		&=-\ip{v}{\nabla\tilde P_k}-\ip{\Div v}{\tilde P_k}
		+(1-\beta)\ip{h}{\partial_\theta\tilde h_k}_\Gamma.
	\end{align*}
	Summing these identities and substituting \eqref{eq:adj-kin}--\eqref{eq:adj-mom}
	gives
	\[
	\ipE{\Lop w}{\psi_k^*}
	=\ipE{w}{\bar\lambda_k\psi_k^*}-\ip{\Div v}{\tilde P_k}
	=\lambda_k\ipE{w}{\psi_k^*}-\ip{\Div v}{\tilde P_k}.
	\]
	
	\emph{Step 4: proof of (iii) and (iv).} Since $\mathcal S$ is isometric on
	$L^2$, $\norm{\tilde v_k}_{L^2}=\norm{u^{(k)}}_{L^2}\asymp1$ and
	$\norm{\tilde h_k}_{L^2(\Gamma)}=\norm{h^{(k)}}_{L^2(\Gamma)}\asymp1$ by
	Lemma~\ref{lem:linear}(ii). Because
	$(\partial_\theta+J)\tilde v_k=(im+2J)\tilde v_k$ and
	$|\Lambda_k|\asymp k^{1/2}$, \eqref{eq:adj-def} gives
	$\norm{\tilde H_k}_{L^2}\le b(m+2)|\Lambda_k|^{-1}\norm{\tilde v_k}_{L^2}\le Ck^{-1/2}$.
	Substituting $\tilde H_k=-\frac{b}{\bar\Lambda_k}(im+2J)\tilde v_k$ and
	$(\partial_\theta+J)\tilde v_k=(im+2J)\tilde v_k$ into \eqref{eq:adj-mom}
	yields the algebraic relation
	\begin{equation}\label{eq:adj-alg}
		\bar a_1\tilde v_k-\bar\kappa J\tilde v_k+\nabla\tilde P_k=0,
		\qquad
		a_1:=\Lambda_k+\frac{\beta m^2}{\Lambda_k},\quad
		\kappa:=2-\frac{2i\beta m}{\Lambda_k},
	\end{equation}
	where $|a_1|\asymp k^{1/2}$ and $|\kappa|\le C$. Taking the third component
	of \eqref{eq:adj-alg} gives $\bar a_1(\tilde v_k)_3=-\partial_3\tilde P_k=-ik\tilde P_k$,
	so $\norm{\tilde P_k}_{L^2}\le(|a_1|/k)\norm{\tilde v_k}_{L^2}\le Ck^{-1/2}$.
	This proves \eqref{eq:adj-norms}.
	
	For \eqref{eq:adj-pair}, rewrite \eqref{eq:adj-alg} as
	$\tilde v_k=-\bar a_1^{-1}\nabla\tilde P_k+\bar a_1^{-1}\bar\kappa J\tilde v_k$.
	Integrating by parts using $\Div u^{(k)}=0$,
	$u^{(k)}\cdot e_r|_\Gamma=\Lambda_kh^{(k)}$, and
	$\tilde P_k|_\Gamma=-(1-\beta)\tilde h_k=-(1-\beta)h^{(k)}$, we obtain
	\begin{align*}
		\ip{u^{(k)}}{\tilde v_k}
		&=-\frac{1}{a_1}\int_\Gamma(u^{(k)}\cdot e_r)\,\overline{\tilde P_k}\,dS
		+\frac{\kappa}{a_1}\ip{u^{(k)}}{J\tilde v_k}\\
		&=\frac{\Lambda_k}{a_1}(1-\beta)\norm{h^{(k)}}_{L^2(\Gamma)}^2
		+\frac{\kappa}{a_1}\ip{u^{(k)}}{J\tilde v_k}.
	\end{align*}
	Consequently,
	\[
	\ipE{\Theta_k}{\psi_k^*}
	=\Bigl(1+\frac{\Lambda_k}{a_1}\Bigr)(1-\beta)\norm{h^{(k)}}_{L^2(\Gamma)}^2
	+\frac{\kappa}{a_1}\ip{u^{(k)}}{J\tilde v_k}
	+\ip{H^{(k)}}{\tilde H_k}.
	\]
	Here $\Lambda_k/a_1=\Lambda_k^2/(\Lambda_k^2+\beta m^2)=1+O(k^{-1})$,
	$(1-\beta)\norm{h^{(k)}}_{L^2(\Gamma)}^2=\frac{2\pi}{1-\beta}>0$,
	$\abs{\frac{\kappa}{a_1}\ip{u^{(k)}}{J\tilde v_k}}\le Ck^{-1/2}$, and
	$\abs{\ip{H^{(k)}}{\tilde H_k}}\le Ck^{-1}$. Increasing $k_0$ if needed, we
	have $\abs{\ipE{\Theta_k}{\psi_k^*}}\ge\frac{2\pi}{1-\beta}$ for all
	$k\ge k_0$. Finally, since $\overline{c'\Theta_k}$ lies in $(-m,-k)$ and is
	therefore orthogonal to $\psi_k^*\in\operatorname{Ran}(\Pi_{m,k})$ in
	$\ipE{\cdot}{\cdot}$, Remark~\ref{rem:normalize} and Lemma~\ref{lem:linear}(ii)
	yield
	\[
	\abs{\ipE{\varphi_k}{\psi_k^*}}
	=\frac{\abs{\ipE{c'\Theta_k}{\psi_k^*}}}{2\norm{\operatorname{Re}(c'\Theta_k)}_{X^{\mu_0}}}
	\ge c_1\,k^{-\mu_0}.
	\]
	
	\emph{Step 5: proof of (v).} Let $T_k(w):=\ipE{w}{\psi_k^*}$. Since
	$\partial_3^n\psi_k^*=(ik)^n\psi_k^*$ and $x_3\in S^1_L$ is periodic with no
	boundary terms, integration by parts in $x_3$ gives, for every integer
	$n\ge0$ and every $w\in X^n$,
	\[
	\abs{T_k(w)}
	=k^{-n}\abs{\ipE{\partial_3^nw}{\psi_k^*}}
	\le k^{-n}\norm{\partial_3^nw}_{X^0}\norm{\psi_k^*}_{X^0}
	\le C_0\,k^{-n}\norm{w}_{X^n},
	\]
	where we used $0<1-\beta<1$ so that
	$\abs{\ipE{z_1}{z_2}}\le\norm{z_1}_{X^0}\norm{z_2}_{X^0}$. Complex
	interpolation of the linear functional $T_k$ between $X^{\lfloor s\rfloor}$
	and $X^{\lfloor s\rfloor+1}$ yields \eqref{eq:adj-dual} for every real
	$s\ge0$.
\end{proof}

\section{Nonlinear structure of the pulled-back system}\label{s:structure}

All nonlinear estimates required for both Theorem~\ref{thm:main} and
Corollary~\ref{cor:quant} follow from a single endpoint $X^2\to X^0$
variational bound.

\begin{lemma}[Structure of the pulled-back system]\label{lem:structure}\mbox{}
	\begin{enumerate}[label={\rm (\roman*)}]
		\item For every integer $\sigma\ge1$, the operator
		$\Lop\colon X^\sigma\to X^{\sigma-1}$ is bounded and commutes with every
		$T_{\alpha,c}$.
		\item \emph{(Endpoint $X^2\to X^0$ quadratic estimate.)} There exists
		$C_2<\infty$, depending only on $(\beta,L,\phi)$, such that for every
		$w=(v,H,h)\in X^2$ with $\norm{h}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$,
		the map $\Phi_h$ is a homeomorphism of $\overline\Omega$ onto
		$\overline{\Omega(h)}$ with $\Phi_h\in W^{1,p}(\Omega)$ for every finite
		$p$ (and is a $C^1$ diffeomorphism if $w\in X^{\mu_0}$ with $\mu_0\ge3$),
		the matrix $A=J_hG^{-1}G^{-\mathsf T}$ is uniformly elliptic, problem
		\eqref{eq:Pcheck} has a unique variational solution
		$\check P[w]\in H^1(\Omega)$ (coinciding with the pressure in
		Definition~\ref{def:classical} whenever $w\in X^{\mu_0}$), and
		\begin{equation}\label{eq:quad2}
			\norm{\Fop(w)}_{X^0}\le C_2\norm{w}_{X^2}^2.
		\end{equation}
		Moreover, if $\Div_gv=\Div_gH=0$, then
		\begin{equation}\label{eq:div2}
			\norm{\Div v}_{L^2(\Omega)}+\norm{\Div H}_{L^2(\Omega)}\le C_2\norm{w}_{X^2}^2.
		\end{equation}
	\end{enumerate}
\end{lemma}

We record the standard Sobolev and geometric tools used in the proof (constants
depend only on $(\Omega,\phi)$):
\begin{enumerate}[label=(\textup{T}\arabic*),leftmargin=*]
	\item Sobolev embeddings on $\Omega$ and $\Gamma$:
	$H^1(\Omega)\hookrightarrow L^6(\Omega)$,
	$H^2(\Omega)\hookrightarrow L^\infty(\Omega)$,
	$H^{3/2}(\Gamma)\hookrightarrow L^\infty(\Gamma)$, and
	$H^1(\Gamma)\hookrightarrow L^p(\Gamma)$ for every $p<\infty$; also
	$H^2(\Gamma)$ is an algebra.
	\item Trace: $H^s(\Omega)\to H^{s-1/2}(\Gamma)$ is bounded for $s>\tfrac12$.
	\item Extension without gain or loss:
	$\norm{Eg}_{H^\tau(\Omega)}+\norm{E_\chi g}_{H^\tau(\Omega)}\le C_\tau\norm{g}_{H^\tau(\Gamma)}$
	for every integer $\tau\ge0$, since $\phi,\chi$ vanish near $r=0$.
	\item Flat Dirichlet problem:
	$(\Delta,\operatorname{Tr}_\Gamma)\colon H^\tau(\Omega)\to H^{\tau-2}(\Omega)\times H^{\tau-1/2}(\Gamma)$
	is an isomorphism for every integer $\tau\ge1$ (with
	$H^{-1}(\Omega):=(H^1_0(\Omega))^*$, by Lax--Milgram for $\tau=1$ and
	elliptic regularity \cite{ADN} for $\tau\ge2$).
	\item Piola identity: for $f\in C^1(\overline\Omega)^3$,
	\begin{equation}\label{eq:piola}
		\Div(J_hG^{-1}f)=J_h\Div_gf\quad\text{in }\Omega,
	\end{equation}
	because $\partial_j\bigl(J_h(G^{-1})_{jk}\bigr)=0$ for the cofactor matrix
	of $G=D\Phi_h$. For $w\in X^2$, one has $B(w)\in L^2(\Omega)$ and
	$J_hG^{-1}B(w)\in L^2(\Omega)$, so \eqref{eq:piola} defines $J_h\Div_gB(w)$
	as an element of $H^{-1}(\Omega)$, coinciding with the pointwise expression
	whenever $w\in X^{\mu_0}$ ($\mu_0\ge3$).
\end{enumerate}

\begin{proof}[Proof of Lemma~\ref{lem:structure}]
	\emph{Part (i).} Let $w\in X^\sigma$ with $\sigma\ge1$. The linear bracket
	$B_{\rm lin}:=\partial_\theta v+Jv-b\partial_\theta H-bJH$ lies in
	$H^{\sigma-1}(\Omega)$, so $-\Div B_{\rm lin}\in H^{\sigma-2}(\Omega)$ and
	the boundary datum $-(1-\beta)h$ lies in
	$H^\sigma(\Gamma)\subset H^{\sigma-1/2}(\Gamma)$. By (T4),
	$\Pop[w]\in H^\sigma(\Omega)$ and $\nabla\Pop[w]\in H^{\sigma-1}(\Omega)$.
	Also, $(v\cdot e_r)|_\Gamma\in H^{\sigma-1/2}(\Gamma)$ by (T2) and
	$\partial_\theta h\in H^{\sigma-1}(\Gamma)$. For commutation, note that
	$\partial_\theta T_{\alpha,0}=T_{\alpha,0}\partial_\theta$ because
	$R_{-\alpha}x^\perp=(R_{-\alpha}x)^\perp$, $J$ commutes with $R_\alpha$,
	$e_r$ is equivariant, translations in $x_3$ commute with every term, and
	$\Pop$ is equivariant by uniqueness for \eqref{eq:Plin}.
	
	\emph{Part (ii).} Let $w=(v,H,h)\in X^2$ with
	$\norm{h}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$. Since $\phi=0$ on
	$[0,\tfrac14]$ and $\eta_\phi=(2(1+\norm{\chi}_{L^\infty}))^{-1}\le\tfrac14$,
	in the orthonormal frame $(e_r,e_\theta,e_3)$ on $\{r\ge\tfrac14\}$ the
	matrix $G=D\Phi_h$ is upper triangular with diagonal
	$(1+E_\chi h,\,1+\psi,\,1)$ and off-diagonal entries
	$\phi(r)\,\partial_\theta h$ and $r\phi(r)\,\partial_3h$, while $G=I$ on
	$\{r\le\tfrac14\}$. Hence $1+E_\chi h\in[\tfrac12,\tfrac32]$,
	$1+\psi\in[\tfrac34,\tfrac54]$,
	$J_h=(1+E_\chi h)(1+\psi)\in[\tfrac38,\tfrac{15}{8}]$, and
	$\norm{G}_{L^\infty}+\norm{G^{-1}}_{L^\infty}\le C(\phi)$, so
	$A=J_hG^{-1}G^{-\mathsf T}$ is uniformly elliptic on $\Omega$:
	$c_0I\le A\le C_0I$ for constants $0<c_0\le C_0<\infty$ depending only on
	$\phi$. Moreover, $\Phi_h$ fixes $\{r\le\tfrac14\}$, maps each ray
	$\{\theta,x_3\ \text{fixed}\}$ monotonically onto $[0,1+h(\theta,x_3)]$, and
	is therefore a homeomorphism of $\overline\Omega$ onto $\overline{\Omega(h)}$
	(and a $C^1$ diffeomorphism when $w\in X^{\mu_0}$ with $\mu_0\ge3$).
	
	Since $G-I=\psi I_h+x_h\otimes\nabla\psi$ (with $I_h$ the horizontal
	identity), (T3) at $\tau=2$ gives
	$\norm{G-I}_{H^1(\Omega)}\le C\norm{h}_{H^2(\Gamma)}\le C\norm{w}_{X^2}$.
	By (T1) ($H^1(\Omega)\hookrightarrow L^6(\Omega)$) together with the exact
	identities $G^{-1}-I=-G^{-1}(G-I)$,
	$J_h-1=E_\chi h+\psi+(E_\chi h)\psi$,
	$J_hG^{-1}-I=(J_h-1)G^{-1}+(G^{-1}-I)$, and
	$A-I=(J_hG^{-1}-I)G^{-\mathsf T}+(G^{-\mathsf T}-I)$, the uniform
	$L^\infty$ bounds on $G^{-1}$ and $J_h$ yield
	\[
	\norm{G-I}_{L^6(\Omega)}+\norm{G^{-1}-I}_{L^6(\Omega)}
	+\norm{J_hG^{-1}-I}_{L^6(\Omega)}+\norm{A-I}_{L^6(\Omega)}
	\le C\norm{w}_{X^2}.
	\]
	By (T1)--(T2), $v|_\Gamma,H|_\Gamma\in H^{3/2}(\Gamma)\hookrightarrow L^\infty(\Gamma)$
	with norm at most $C\norm{w}_{X^2}$. Since $1+h\ge\tfrac34$ and
	$\norm{\nabla_\Gamma h}_{L^\infty(\Gamma)}\le\eta_\phi\le\tfrac14$, we have
	pointwise $|K(w)|\le 2|v|_\Gamma|$ on $\Gamma$, and hence
	\begin{align*}
		\norm{K(w)}_{L^3(\Gamma)}&\le 2\norm{v|_\Gamma}_{L^3(\Gamma)}
		\le C\norm{w}_{X^2},\\
		\norm{\Fop_h(w)}_{L^2(\Gamma)}
		&\le 2\norm{v|_\Gamma}_{L^\infty(\Gamma)}\norm{\nabla_\Gamma h}_{L^2(\Gamma)}
		\le C\norm{w}_{X^2}^2.
	\end{align*}
	Integrating $|E(K)|^3$ in cylindrical coordinates gives
	$\norm{E(K)}_{L^3(\Omega)}\le\norm{K}_{L^3(\Gamma)}\le C\norm{w}_{X^2}$, and
	likewise $\norm{\partial_\theta\psi}_{L^6(\Omega)}\le C\norm{\partial_\theta\psi}_{H^1(\Omega)}\le C\norm{w}_{X^2}$.
	Since $1+E_\chi h\ge\tfrac12$, we have
	$\norm{v}_{L^6(\Omega)}+\norm{\nabla v}_{L^6(\Omega)}+\norm{D_hv}_{L^6(\Omega)}\le C\norm{w}_{X^2}$
	(and similarly for $H$). H\"older's inequality
	($L^3\cdot L^6\subset L^2$ and $L^6\cdot L^6\subset L^3\hookrightarrow L^2$)
	therefore bounds every nonpressure term of $\Fop_v(w)$ and $\Fop_H(w)$, as
	well as $B(w)-B_{\rm lin}(w)$, in $L^2(\Omega)$ by $C\norm{w}_{X^2}^2$.
	Moreover, if $\Div_gv=\Div_gH=0$, then
	$\Div v=-\tr\bigl((G^{-1}-I)\nabla v\bigr)$ satisfies
	\[
	\norm{\Div v}_{L^2(\Omega)}
	\le C\norm{G^{-1}-I}_{L^6(\Omega)}\norm{\nabla v}_{L^6(\Omega)}
	\le C\norm{w}_{X^2}^2,
	\]
	and likewise for $\Div H$, proving \eqref{eq:div2}.
	
	For the pressure, $B_{\rm lin}(w)\in H^1(\Omega)\hookrightarrow L^6(\Omega)$
	with norm at most $C\norm{w}_{X^2}$, and
	$h^2\in H^2(\Gamma)\hookrightarrow H^{1/2}(\Gamma)$ (by (T1)) with
	$\norm{h^2}_{H^{1/2}(\Gamma)}\le C\norm{w}_{X^2}^2$. By (T5) applied to
	$B=B(w)$, the right-hand side $-J_h\Div_gB$ of \eqref{eq:Pcheck} equals
	$-\Div W$ in $H^{-1}(\Omega)$, where $W:=J_hG^{-1}B(w)\in L^2(\Omega)$.
	Thus, for zero-trace test functions,
	\[
	\int_\Omega A\nabla\check P\cdot\nabla\zeta\,dx
	=-\int_\Omega W\cdot\nabla\zeta\,dx,\qquad \zeta\in H^1_0(\Omega).
	\]
	Choosing a lifting $P_g\in H^1(\Omega)$ of the Dirichlet trace
	$g:=-(1-\beta)(h+\tfrac12h^2)\in H^{1/2}(\Gamma)$, Lax--Milgram for the
	coercive symmetric matrix $A$ ($c_0I\le A\le C_0I$) gives a unique
	variational solution $\check P[w]\in H^1(\Omega)$ with trace $g$. By (T4)
	with $\tau=2$, $\Pop[w]\in H^2(\Omega)$ and
	$\norm{\nabla\Pop[w]}_{L^6(\Omega)}\le C\norm{w}_{X^2}$. Set
	$Q:=\check P[w]-\Pop[w]\in H^1(\Omega)$ and
	\[
	F:=(A-I)\nabla\Pop[w]+(J_hG^{-1}-I)B_{\rm lin}(w)
	+J_hG^{-1}\bigl(B(w)-B_{\rm lin}(w)\bigr).
	\]
	Subtracting the weak equations for $\check P[w]$ and $\Pop[w]$ yields
	\[
	\int_\Omega A\nabla Q\cdot\nabla\zeta\,dx
	=-\int_\Omega F\cdot\nabla\zeta\,dx,\qquad \zeta\in H^1_0(\Omega),
	\qquad Q|_\Gamma=-\tfrac12(1-\beta)h^2.
	\]
	Using $L^6\cdot L^6\subset L^3\hookrightarrow L^2$, the uniform $L^\infty$
	bound on $J_hG^{-1}$, and the quadratic $L^2$ bound on $B-B_{\rm lin}$, we
	have
	\[
	\norm{F}_{L^2(\Omega)}
	\le C\norm{A-I}_{L^6}\norm{\nabla\Pop[w]}_{L^6}
	+C\norm{J_hG^{-1}-I}_{L^6}\norm{B_{\rm lin}}_{L^6}
	+C\norm{B-B_{\rm lin}}_{L^2}
	\le C\norm{w}_{X^2}^2.
	\]
	Let $\tilde g\in H^1(\Omega)$ be the harmonic extension of
	$-\tfrac12(1-\beta)h^2$; by (T4) at $\tau=1$,
	$\norm{\tilde g}_{H^1(\Omega)}\le C\norm{h^2}_{H^{1/2}(\Gamma)}\le C\norm{w}_{X^2}^2$.
	Testing the weak equation for $Q$ with $Q_0:=Q-\tilde g\in H^1_0(\Omega)$
	and applying $c_0I\le A\le C_0I$ and Poincar\'e's inequality gives
	$\norm{Q}_{H^1(\Omega)}\le C\norm{w}_{X^2}^2$. Finally,
	\[
	\nabla_g\check P[w]-\nabla\Pop[w]
	=(G^{-\mathsf T}-I)\nabla\Pop[w]+G^{-\mathsf T}\nabla Q
	\]
	has $L^2(\Omega)$-norm bounded by $C\norm{w}_{X^2}^2$ (by $L^6\cdot L^6\hookrightarrow L^2$
	for the first term and the $L^\infty$ bound on $G^{-\mathsf T}$ for the
	second). Combining all components establishes \eqref{eq:quad2}.
\end{proof}

\section{Frequency-uniform exactly compatible data}\label{s:data}

We now show that the Piola--Neumann compatibility correction of $\delta\varphi_k$
enjoys a \emph{frequency-uniform} quadratic remainder estimate on a uniform
amplitude interval $0<\delta\le\delta_0$ independent of $k$. The construction
and remainder scales are summarized in Figure~\ref{fig:compat}.

\begin{lemma}[Frequency-uniform compatible data]\label{lem:data}
	Fix an integer $\mu_0\ge3$ and $m\ge0$, let $k_0=k_0(\beta,m)\ge1$ be as in
	Lemma~\ref{lem:adjoint}, let $k\in\frac{2\pi}{L}\Z$ with $k\ge k_0$, and
	write $\varphi_k=(v_k,H_k,h_k)$ for the normalized eigenmode of
	Remark~\ref{rem:normalize}. For smooth $h$ on $\Gamma$, put
	$\mathcal M_h:=J_h^{-1}G$, so that $\mathbb P_h\mathcal M_h=I$, and write
	\[
	n_h:=e_r-\frac{\partial_\theta h}{1+h}\,e_\theta-\partial_3h\,e_3
	\]
	for the pullback of $\nabla(r-1-h)$, the unnormalized normal of $\Gamma(h)$.
	With $h^\delta:=\delta h_k$, consider the Neumann problem on the moving
	domain
	\begin{equation}\label{eq:neumann}
		\begin{aligned}
			&\Delta\tilde q^\delta=0\ \ \text{in }\Omega(h^\delta),\qquad
			\int_{\Omega(h^\delta)}\tilde q^\delta\,dx=0,\\
			&\partial_\nu\tilde q^\delta
			=-\bigl(H_0+\delta\,(\mathcal M_{h^\delta}H_k)\circ\Phi_{h^\delta}^{-1}\bigr)\cdot\nu
			\ \ \text{on }\Gamma(h^\delta),
		\end{aligned}
	\end{equation}
	where $\nu$ is the outward unit normal of $\Gamma(h^\delta)$, and set
	\begin{equation}\label{eq:datum}
		w_0^{\delta,k}:=\Bigl(\mathcal M_{h^\delta}(\delta v_k),\ \ 
		\delta\,\mathcal M_{h^\delta}H_k+\nabla\tilde q^\delta\circ\Phi_{h^\delta},\ \ \delta h_k\Bigr).
	\end{equation}
	There exist constants $\delta_0\in(0,1]$ and $C<\infty$, depending only on
	$(\beta,m,L,\mu_0,\phi)$ and \emph{independent of $k$}, such that for every
	$k\ge k_0$ and every $0<\delta\le\delta_0$:
	\begin{enumerate}[label={\rm (\roman*)}]
		\item problem \eqref{eq:neumann} has a unique mean-zero solution
		$\tilde q^\delta$, smooth on $\overline{\Omega(h^\delta)}$, and the
		field $w_0^{\delta,k}$ is real-valued, smooth on $\overline\Omega$, and
		belongs to $\Dat$;
		\item writing $w_0^{\delta,k}=\delta\varphi_k+\varrho^{\delta,k}$ with
		$\varrho^{\delta,k}=(\varrho^{\delta,k}_v,\varrho^{\delta,k}_H,0)$, one has
		the $k$-uniform remainder estimates
		\begin{equation}\label{eq:datum-asym}
			\norm{\varrho^{\delta,k}}_{X^{\mu_0}}\le C\,\delta^2 k^{1-\mu_0},
			\qquad
			\norm{\varrho^{\delta,k}}_{X^0}\le C\,\delta^2 k^{1-2\mu_0};
		\end{equation}
		\item if $m=0$, then $\tilde q^\delta=0$, the magnetic component of
		$w_0^{\delta,k}$ vanishes, and $w_0^{\delta,k}$ is invariant under the
		rotations $T_{\alpha,0}$.
	\end{enumerate}
\end{lemma}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \tikzset{fbox/.style={anchor=north west, text width=2.86cm, minimum height=4.45cm,
      inner sep=4pt, align=center, rounded corners=2pt}}

  \node[fbox, draw=oiBlue, line width=0.9pt, fill=oiBlue!10] (n1) at (0,0) {%
    \mbox{{\bfseries Leading mode}}\\[3pt]
    \mbox{$\delta\varphi_k=\delta(v_k,H_k,h_k)$}\\[3pt]
    \mbox{$h^\delta=\delta h_k$}\\[3pt]
    \mbox{$\Div v_k=\Div H_k=0$}\\[2pt]
    \mbox{$H_k\cdot e_r=b\,\partial_\theta h_k$}\\[3pt]
    \mbox{$h_k:\ \text{mode }(m,k)$}};

  \node[fbox, draw=oiGreen, line width=1pt, dashed, fill=oiGreen!10] (n2) at (4.04,0) {%
    \mbox{{\bfseries Pushforward}}\\[3pt]
    \mbox{$\Phi_{h^\delta}:\Omega\to\Omega(h^\delta)$}\\[3pt]
    \mbox{$\mathcal M_{h^\delta}=J_{h^\delta}^{-1}G$}\\[2pt]
    \mbox{$\mathbb P_{h^\delta}\mathcal M_{h^\delta}=I$}\\[3pt]
    \mbox{$\text{push by }\circ\Phi_{h^\delta}^{-1}$}\\[1pt]
    \mbox{$\text{onto }\Omega(h^\delta)$}\\[3pt]
    \mbox{$\text{residual flux on }\Gamma(h^\delta)$}};

  \node[fbox, draw=oiOrange, line width=1.1pt, dashdotted, fill=oiOrange!14] (n3) at (8.08,0) {%
    \mbox{{\bfseries Neumann step}}\\[3pt]
    \mbox{$\Delta\tilde q^\delta=0\ \text{in }\Omega(h^\delta)$}\\
    \mbox{$\text{mean-zero}$}\\[3pt]
    \mbox{$\partial_\nu\tilde q^\delta\ \text{cancels flux}$}\\
    \mbox{$\text{on }\Gamma(h^\delta)$}\\[3pt]
    \mbox{$q^\delta=\tilde q^\delta\circ\Phi_{h^\delta}$}\\
    \mbox{$A_{h^\delta}\nabla q^\delta\cdot e_r=f^\delta$}\\[2pt]
    \mbox{$f^\delta=\tfrac12 b\,\delta^2\partial_\theta(h_k^2)$}\\
    \mbox{$\text{single mode }(2m,2k)$}};

  \node[fbox, draw=oiPurple, line width=1.1pt, fill=oiPurple!12] (n4) at (12.12,0) {%
    \mbox{{\bfseries Compatible datum}}\\[3pt]
    \mbox{$w_0^{\delta,k}\in\Dat$}\\
    \mbox{$w_0^{\delta,k}=\delta\varphi_k+\varrho^{\delta,k}$}\\[2pt]
    \mbox{$v^\delta=\mathcal M_{h^\delta}(\delta v_k)$}\\
    \mbox{$\begin{aligned}H^\delta={}&\delta\mathcal M_{h^\delta}H_k\\
      &+\nabla_g q^\delta\end{aligned}$}\\
    \mbox{$h^\delta=\delta h_k$}\\[2pt]
    \mbox{$\Div_gv^\delta=0$}\\
    \mbox{$\Div_gH^\delta=0$}\\
    \mbox{$(\mathbb P_{h^\delta}H^\delta)\cdot e_r$}\\
    \mbox{$=b(1+h^\delta)\partial_\theta h^\delta$}};

  \draw[->, line width=0.9pt, black] (n1.east) -- (n2.west);
  \path (n1.east) -- (n2.west) node[midway, above=3pt] {$\Phi_{h^\delta}$};
  \draw[->, line width=0.9pt, black] (n2.east) -- (n3.west);
  \path (n2.east) -- (n3.west) node[midway, above=3pt] {flux};
  \draw[->, line width=0.9pt, black] (n3.east) -- (n4.west);
  \path (n3.east) -- (n4.west) node[midway, above=3pt] {$\tilde q^\delta$};

  \node[anchor=north west, text width=5.9cm, minimum height=2.55cm,
        inner sep=5pt, align=center, rounded corners=2pt,
        draw=oiGreen, line width=1pt, dashed, fill=oiGreen!8] (bl) at (0,-5.85) {%
    \mbox{{\bfseries Axisymmetric branch $m=0$}}\\[3pt]
    \mbox{$\partial_\theta h^\delta=0,\quad H_k=0,\quad f^\delta=0$}\\[3pt]
    \mbox{$\tilde q^\delta=0,\qquad H^\delta=0$}\\[3pt]
    \mbox{$w_0^{\delta,k}\ \text{invariant under }T_{\alpha,0}$}};

  \node[anchor=north west, text width=7.0cm, minimum height=2.55cm,
        inner sep=5pt, align=center, rounded corners=2pt,
        draw=oiBlue, line width=0.9pt, fill=oiSky!12] (br) at (7.6,-5.85) {%
    \mbox{{\bfseries Frequency-uniform remainder}}\\[2pt]
    \mbox{$\delta_0\ \text{independent of }k$}\\[3pt]
    \mbox{$\|\varrho^{\delta,k}\|_{X^{\mu_0}}\le C\delta^2 k^{1-\mu_0}$}\\[1pt]
    \mbox{$\|\varrho^{\delta,k}\|_{X^0}\le C\delta^2 k^{1-2\mu_0}$}\\[2pt]
    \mbox{$\text{ratio to }\delta\varphi_k\text{ in }X^{\mu_0}\text{ or }X^0\text{: }O(\delta k^{1-\mu_0})$}};

  \draw[->, line width=0.9pt, black] (n1.south) -- (n1.south |- bl.north);
  \path (n1.south) -- (n1.south |- bl.north) node[midway, right=2pt] {$m=0$};
  \draw[->, line width=0.9pt, black] (n3.south) -- (n3.south |- br.north);
  \draw[->, line width=0.9pt, black] (n4.south) -- (n4.south |- br.north);
\end{tikzpicture}
\caption{Construction of the frequency-uniform exactly compatible data of
Lemma~\ref{lem:data}. Upper row: starting from $\delta\varphi_k$, the map
$\mathcal M_{h^\delta}=J_{h^\delta}^{-1}G$ and composition by $\Phi_{h^\delta}^{-1}$
give the divergence-free perturbation on $\Omega(h^\delta)$, and the mean-zero
harmonic potential $\tilde q^\delta$ cancels the residual normal magnetic flux on
$\Gamma(h^\delta)$ so that \eqref{eq:compat} holds on $(\Omega,\Gamma)$ (equivalently,
$\Div H^{\rm tot}=0$ in $\Omega(h^\delta)$ and $H^{\rm tot}\cdot N=0$ on
$\Gamma(h^\delta)$). Writing $(v^\delta,H^\delta,h^\delta)=w_0^{\delta,k}$ for the
components of \eqref{eq:datum} and $q^\delta:=\tilde q^\delta\circ\Phi_{h^\delta}$
as in \eqref{eq:neumann-pullback}, the magnetic field is
$H^\delta=\delta\mathcal M_{h^\delta}H_k+(\nabla\tilde q^\delta)\circ\Phi_{h^\delta}
=\delta\mathcal M_{h^\delta}H_k+\nabla_g q^\delta$, and $\varrho^{\delta,k}_h=0$.
Lower left: reduction for $m=0$ (Remark~\ref{rem:magmodes}). Lower right: $k$-uniform
remainder bounds \eqref{eq:datum-asym}; by \eqref{eq:phiscale} with
$\|\varphi_k\|_{X^{\mu_0}}=1$ and $\|\varphi_k\|_{X^0}\asymp k^{-\mu_0}$, the ratio
$\|\varrho^{\delta,k}\|_{X^\sigma}/\|\delta\varphi_k\|_{X^\sigma}$ is
$O(\delta k^{1-\mu_0})$ for $\sigma\in\{0,\mu_0\}$.}
\label{fig:compat}
\end{figure}

\begin{proof}
	\emph{Step 0: linear constraints.} By Lemma~\ref{lem:linear}(i) and
	Remark~\ref{rem:normalize}, $\varphi_k=u_k(0)$ is real, smooth on
	$\overline\Omega$, and satisfies
	\begin{equation}\label{eq:linconstr}
		\Div v_k=\Div H_k=0\ \ \text{in }\Omega,\qquad
		H_k\cdot e_r=b\,\partial_\theta h_k\ \ \text{on }\Gamma.
	\end{equation}
	
	\emph{Step 1: $k$-uniform geometry bounds.} By \eqref{eq:hk-single},
	$h_k(\theta,x_3)=a_k\cos(m\theta+kx_3+\gamma_k)$ with
	$|a_k|\le Ck^{-\mu_0}$. Since $\phi=0$ on $[0,\tfrac14]$, polar coordinates
	$(r,\theta,x_3)$ form a smooth chart with uniformly bounded derivatives on
	the support of $\psi^\delta:=Eh^\delta=\delta\phi(r)h_k(\theta,x_3)$.
	Differentiating in $r$ hits only $\phi$, differentiating in $\theta$ brings
	down the fixed factor $m$, and differentiating in $x_3$ brings down $k\ge1$.
	Hence, for every integer $j\ge0$,
	\[
	\norm{\nabla^j\psi^\delta}_{L^\infty(\Omega)}\le C_j\,\delta k^{j-\mu_0},
	\qquad
	\norm{\nabla_\Gamma^jh^\delta}_{L^\infty(\Gamma)}\le C_j\,\delta k^{j-\mu_0}.
	\]
	Since $G-I=\psi^\delta I_h+x_h\otimes\nabla\psi^\delta$, we obtain for every
	integer $j\ge0$,
	\begin{equation}\label{eq:G-Cinf}
		\norm{\nabla^j(G-I)}_{L^\infty(\Omega)}\le C_j\,\delta k^{j+1-\mu_0}.
	\end{equation}
	Moreover, $Ge_3=e_3+(\partial_3\psi^\delta)x_h$ together with \eqref{eq:Gid}
	shows that $G$ is upper triangular in the frame $(x_h,x^\perp,e_3)$ with
	diagonal $(1+E_\chi h^\delta,1+\psi^\delta,1)$ (and $G=I$ near the axis), so
	$J_{h^\delta}=(1+E_\chi h^\delta)(1+\psi^\delta)$ on $\overline\Omega$.
	
	Choose $\delta_0\in(0,1]$ small enough (independent of $k$, since
	$k^{1-\mu_0}\le1$) that for all $0<\delta\le\delta_0$ and $k\ge k_0$,
	$\norm{h^\delta}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$ and
	$\norm{G-I}_{L^\infty(\Omega)}\le\tfrac14$. Then $1+E_\chi h^\delta\ge\tfrac12$,
	$1+\psi^\delta\ge\tfrac12$, $J_{h^\delta}\ge\tfrac14$, and $G$ takes values
	in the fixed compact set $\{M\in\R^{3\times3}:|M-I|\le\tfrac14\}$, on which
	the maps $M\mapsto(\det M)^{-1}M-I$, $M\mapsto M^{-\mathsf T}-I$, and
	$M\mapsto(\det M)M^{-1}M^{-\mathsf T}-I$ are smooth and vanish at $M=I$.
	Applying Fa\`a di Bruno's formula to any such smooth map $F(G-I)$ gives, for
	each multi-index $|\alpha|=j\ge1$, a linear combination of products
	$\prod_{i=1}^p\partial^{\alpha_i}(G-I)$ with $p\ge1$, $|\alpha_i|\ge1$, and
	$\sum_{i=1}^p|\alpha_i|=j$. By \eqref{eq:G-Cinf}, each product is bounded in
	$L^\infty(\Omega)$ by
	\[
	C\prod_{i=1}^p\bigl(\delta k^{|\alpha_i|+1-\mu_0}\bigr)
	=C\,\delta^p k^{j+p(1-\mu_0)}
	\le C\,\delta k^{j+1-\mu_0},
	\]
	because $\delta\le1$, $p\ge1$, $k\ge1$, and $1-\mu_0\le-2<0$. Including
	$j=0$ by the mean value theorem, we obtain for every integer $j\ge0$,
	\begin{equation}\label{eq:M-Cinf}
		\norm{\nabla^j(\mathcal M_{h^\delta}-I)}_{L^\infty(\Omega)}
		+\norm{\nabla^j(G^{-\mathsf T}-I)}_{L^\infty(\Omega)}
		+\norm{\nabla^j(A_{h^\delta}-I)}_{L^\infty(\Omega)}
		\le C_j\,\delta k^{j+1-\mu_0},
	\end{equation}
	where $A_{h^\delta}:=J_{h^\delta}G^{-1}G^{-\mathsf T}$ and $C_j$ is
	independent of $k$ and $\delta$.
	
	\emph{Step 2: the normal Piola identity.} Near $r=1$, $\phi=\chi=1$, so on
	$\Gamma$ in the frame $(e_r,e_\theta,e_3)$,
	\[
	G=\begin{pmatrix}1+h&\partial_\theta h&\partial_3h\\0&1+h&0\\0&0&1\end{pmatrix},
	\qquad J_h=(1+h)^2,
	\]
	and $J_hG^{-\mathsf T}e_r=\bigl(1+h,\,-\partial_\theta h,\,-(1+h)\partial_3h\bigr)=(1+h)\,n_h$,
	which gives
	\begin{equation}\label{eq:piola-normal}
		(J_hG^{-1}f)\cdot e_r=(1+h)\,f\cdot n_h,\qquad
		G^{\mathsf T}n_h=(1+h)\,e_r\qquad\text{on }\Gamma.
	\end{equation}
	In particular, for $f=V\circ\Phi_h$, $\Div_gf=(\Div V)\circ\Phi_h$, and
	since $H_0\circ\Phi_h=b(1+h)e_\theta$ on $\Gamma$,
	$\mathbb P_h(H_0\circ\Phi_h)\cdot e_r=-b(1+h)\partial_\theta h$. Thus
	\eqref{eq:compat} is equivalent to $\Div u=\Div H^{\rm tot}=0$ in
	$\Omega(h)$ and $H^{\rm tot}\cdot\nabla(r-1-h)=0$ on $\Gamma(h)$.
	
	\emph{Step 3: solvability and $k$-uniform estimates for \eqref{eq:neumann}.}
	By (T5) and \eqref{eq:linconstr}, the field
	$H_0+\delta(\mathcal M_{h^\delta}H_k)\circ\Phi_{h^\delta}^{-1}$ is
	divergence-free in the periodic cylinder $\Omega(h^\delta)$, so its total
	boundary flux vanishes and \eqref{eq:neumann} admits a unique smooth
	mean-zero solution $\tilde q^\delta$ on $\overline{\Omega(h^\delta)}$
	\cite{ADN}. Set $F^\delta:=r-1-h^\delta$; then
	$(\nabla F^\delta)\circ\Phi_{h^\delta}=n_{h^\delta}$, and
	\eqref{eq:piola-normal} together with \eqref{eq:linconstr} yields on $\Gamma$:
	\begin{align*}
		\Bigl(\bigl(H_0+\delta\,(\mathcal M_{h^\delta}H_k)\circ\Phi_{h^\delta}^{-1}\bigr)\cdot\nabla F^\delta\Bigr)\circ\Phi_{h^\delta}
		&=-b\,\partial_\theta h^\delta+\frac{\delta}{1+h^\delta}\,H_k\cdot e_r\\
		&=-\frac{b\,h^\delta\,\partial_\theta h^\delta}{1+h^\delta}.
	\end{align*}
	Setting $q^\delta:=\tilde q^\delta\circ\Phi_{h^\delta}$, the pulled-back
	conormal flux is
	$A_{h^\delta}\nabla q^\delta\cdot e_r=(1+h^\delta)(\partial_{\nabla F^\delta}\tilde q^\delta)\circ\Phi_{h^\delta}=f^\delta$,
	where
	\[
	f^\delta:=b\,h^\delta\partial_\theta h^\delta
	=\tfrac12 b\,\delta^2\partial_\theta(h_k^2)
	=-\tfrac12 bm\,\delta^2 a_k^2\sin(2m\theta+2kx_3+2\gamma_k)
	\]
	by \eqref{eq:hk-single}. Thus $q^\delta\in C^\infty(\overline\Omega)$ solves
	\begin{equation}\label{eq:neumann-pullback}
		\Div(A_{h^\delta}\nabla q^\delta)=0\quad\text{in }\Omega,
		\qquad A_{h^\delta}\nabla q^\delta\cdot e_r=f^\delta
		\quad\text{on }\Gamma,
	\end{equation}
	with $\int_\Gamma f^\delta\,dS=0$ and, since $f^\delta$ is a single mode of
	frequency $(2m,2k)$ with $|a_k|\le Ck^{-\mu_0}$,
	\begin{equation}\label{eq:fdelta-norm}
		\norm{f^\delta}_{H^\tau(\Gamma)}\le C_\tau\,\delta^2 k^{\tau-2\mu_0}
		\qquad\text{for every real }\tau\ge0.
	\end{equation}
	
	Let $q_0^\delta:=q^\delta-|\Omega|^{-1}\int_\Omega q^\delta\,dx$ be the
	flat-mean-zero shift (which satisfies $\nabla q_0^\delta=\nabla q^\delta$ and
	solves \eqref{eq:neumann-pullback}). By uniform ellipticity
	$A_{h^\delta}\ge c_0I$ (Lemma~\ref{lem:structure}(ii)), the trace theorem,
	and Poincar\'e's inequality,
	\begin{equation}\label{eq:q0-H1}
		\norm{q_0^\delta}_{H^1(\Omega)}
		\le C\norm{f^\delta}_{L^2(\Gamma)}
		\le C\,\delta^2 k^{-2\mu_0}.
	\end{equation}
	To estimate higher derivatives uniformly in $k$, rewrite
	\eqref{eq:neumann-pullback} as a flat Neumann problem:
	\[
	\Delta q_0^\delta=-\Div\bigl((A_{h^\delta}-I)\nabla q_0^\delta\bigr)\ \text{ in }\Omega,
	\qquad
	\partial_rq_0^\delta\big|_\Gamma=f^\delta-\bigl((A_{h^\delta}-I)\nabla q_0^\delta\bigr)\cdot e_r\ \text{ on }\Gamma.
	\]
	Standard elliptic regularity for the flat Neumann problem on the smooth
	periodic cylinder $\Omega$ \cite{ADN} together with the trace theorem (T2)
	gives, for every integer $n\ge1$,
	\begin{equation}\label{eq:flat-neumann}
		\norm{q_0^\delta}_{H^{n+1}(\Omega)}
		\le C_n^{\rm ell}\Bigl(
		\norm{(A_{h^\delta}-I)\nabla q_0^\delta}_{H^n(\Omega)}
		+\norm{f^\delta}_{H^{n-1/2}(\Gamma)}
		+\norm{q_0^\delta}_{H^1(\Omega)}
		\Bigr).
	\end{equation}
	We prove by finite induction on $n=1,\dots,\mu_0$ that, after shrinking
	$\delta_0\in(0,1]$ (independently of $k$),
	\begin{equation}\label{eq:q0-ind}
		\norm{q_0^\delta}_{H^{n+1}(\Omega)}
		\le K_n\,\delta^2 k^{n-\frac12-2\mu_0},
		\qquad 1\le n\le\mu_0.
	\end{equation}
	Indeed, for any multi-index $|\alpha|\le n$, Leibniz's rule and
	\eqref{eq:M-Cinf} yield
	\[
	\norm{\partial^\alpha\bigl((A_{h^\delta}-I)\nabla q_0^\delta\bigr)}_{L^2}
	\le C\delta k^{1-\mu_0}\norm{q_0^\delta}_{H^{n+1}}
	+\sum_{\substack{\gamma\le\alpha\\|\gamma|\ge1}}
	C\delta k^{|\gamma|+1-\mu_0}\norm{q_0^\delta}_{H^{|\alpha|-|\gamma|+1}},
	\]
	so summing over $|\alpha|\le n$ bounds the leading contribution in
	$\norm{(A_{h^\delta}-I)\nabla q_0^\delta}_{H^n(\Omega)}$ by
	$\widetilde C_n\,\delta k^{1-\mu_0}\norm{q_0^\delta}_{H^{n+1}(\Omega)}$ for
	a constant $\widetilde C_n$ independent of $k$ and $\delta$. Choosing
	$\delta_0\in(0,1]$ so that $C_n^{\rm ell}\widetilde C_n\delta_0\le\tfrac12$
	for all $1\le n\le\mu_0$ allows us to absorb this term into the left-hand
	side of \eqref{eq:flat-neumann} (since $q_0^\delta\in C^\infty(\overline\Omega)$
	and $k^{1-\mu_0}\le1$). In the remaining sum, put
	$m':=|\alpha|-|\gamma|\in\{0,\dots,n-1\}$, so $|\gamma|\le n-m'$:
	\begin{itemize}[leftmargin=*]
		\item if $m'=0$, then \eqref{eq:q0-H1} bounds the term by
		$C\delta k^{n+1-\mu_0}\cdot\delta^2 k^{-2\mu_0}
		=C\delta^3 k^{n+1-3\mu_0}
		\le C\delta^2 k^{n-\frac12-2\mu_0}$, since $\mu_0\ge3>\tfrac32$;
		\item if $1\le m'\le n-1$, the inductive hypothesis at order $m'$ bounds
		the term by
		$C\delta k^{n-m'+1-\mu_0}\cdot K_{m'}\delta^2 k^{m'-\frac12-2\mu_0}
		=CK_{m'}\delta^3 k^{n+\frac12-3\mu_0}
		\le C\delta^2 k^{n-\frac12-2\mu_0}$, since $\mu_0\ge3>1$.
	\end{itemize}
	Finally, \eqref{eq:fdelta-norm} and \eqref{eq:q0-H1} bound
	$\norm{f^\delta}_{H^{n-1/2}(\Gamma)}+\norm{q_0^\delta}_{H^1(\Omega)}$ by
	$C_n\delta^2 k^{n-\frac12-2\mu_0}$ (as $n-\tfrac12>0$). Substituting into
	\eqref{eq:flat-neumann} closes the induction and proves \eqref{eq:q0-ind}.
	
	Since $(\nabla\tilde q^\delta)\circ\Phi_{h^\delta}=G^{-\mathsf T}\nabla q_0^\delta
	=\nabla q_0^\delta+(G^{-\mathsf T}-I)\nabla q_0^\delta$, the exact same
	Leibniz estimate using \eqref{eq:M-Cinf}, \eqref{eq:q0-H1}, and
	\eqref{eq:q0-ind} gives
	\begin{equation}\label{eq:qbound}
		\norm{(\nabla\tilde q^\delta)\circ\Phi_{h^\delta}}_{H^{\mu_0}(\Omega)}
		\le C\,\delta^2 k^{-\mu_0-\frac12},
		\qquad
		\norm{(\nabla\tilde q^\delta)\circ\Phi_{h^\delta}}_{L^2(\Omega)}
		\le C\,\delta^2 k^{-2\mu_0}.
	\end{equation}
	
	\emph{Step 4: exact constraints and remainder bounds.} Since
	$\mathbb P_{h^\delta}\mathcal M_{h^\delta}=I$,
	\[
	\mathbb P_{h^\delta}v^\delta=\delta v_k,\qquad
	\mathbb P_{h^\delta}H^\delta=\delta H_k+A_{h^\delta}\nabla q^\delta.
	\]
	By (T5) and \eqref{eq:linconstr}, $J_{h^\delta}\Div_gv^\delta=\delta\Div v_k=0$.
	The Eulerian magnetic field
	$H^\delta\circ\Phi_{h^\delta}^{-1}=\delta(\mathcal M_{h^\delta}H_k)\circ\Phi_{h^\delta}^{-1}+\nabla\tilde q^\delta$
	is divergence-free in $\Omega(h^\delta)$ by Step~3, and
	$H_0+H^\delta\circ\Phi_{h^\delta}^{-1}$ is tangent to $\Gamma(h^\delta)$ by
	\eqref{eq:neumann}. Hence $w_0^{\delta,k}\in\Dat$ for all
	$0<\delta\le\delta_0$ and $k\ge k_0$.
	
	For the remainder
	$\varrho^{\delta,k}_v=(\mathcal M_{h^\delta}-I)(\delta v_k)$,
	$\varrho^{\delta,k}_H=(\mathcal M_{h^\delta}-I)(\delta H_k)+(\nabla\tilde q^\delta)\circ\Phi_{h^\delta}$,
	and $\varrho^{\delta,k}_h=0$, Leibniz's rule, \eqref{eq:M-Cinf}, and
	\eqref{eq:phiscale} give, for every multi-index $|\alpha|\le\mu_0$,
	\begin{align*}
		\norm{\partial^\alpha\bigl((\mathcal M_{h^\delta}-I)(\delta v_k)\bigr)}_{L^2}
		&\le\sum_{\gamma\le\alpha}\binom{\alpha}{\gamma}
		\norm{\partial^\gamma(\mathcal M_{h^\delta}-I)}_{L^\infty}
		\norm{\delta\partial^{\alpha-\gamma}v_k}_{L^2}\\
		&\le\sum_{\gamma\le\alpha}C\,\delta k^{|\gamma|+1-\mu_0}\cdot\delta k^{|\alpha|-|\gamma|-\mu_0}
		\le C\,\delta^2 k^{|\alpha|+1-2\mu_0}.
	\end{align*}
	Taking $|\alpha|\le\mu_0$ gives
	$\norm{\varrho^{\delta,k}_v}_{H^{\mu_0}}\le C\delta^2 k^{1-\mu_0}$, while
	$|\alpha|=0$ gives
	$\norm{\varrho^{\delta,k}_v}_{L^2}\le C\delta^2 k^{1-2\mu_0}$. The exact same
	estimates hold for $(\mathcal M_{h^\delta}-I)(\delta H_k)$ (even smaller by
	$k^{-1/2}$). Combining these with \eqref{eq:qbound} proves
	\eqref{eq:datum-asym}.
	
	\emph{Step 5: reality and the case $m=0$.} The fields $v_k,H_k,h_k$, the
	matrices $G,J_h,\mathcal M_h$, and the data of \eqref{eq:neumann} are real,
	so $w_0^{\delta,k}$ is real. If $m=0$, then $\partial_\theta h^\delta=0$ and
	$H_k=0$ by Remark~\ref{rem:magmodes}, so $f^\delta=0$, $\tilde q^\delta=0$,
	and the magnetic component of $w_0^{\delta,k}$ vanishes. Finally,
	$\Phi_h\circ R_\alpha=R_\alpha\circ\Phi_h$ for $\theta$-independent $h$, so
	$\mathcal M_h$ commutes with $T_{\alpha,0}$, and $w_0^{\delta,k}$ is
	invariant under $T_{\alpha,0}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:nolip}}\label{s:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
	Fix $\mu_0\ge3$, $0<\beta<1$, $m\in\Z_{\ge0}$, a real number $s\in[2,\mu_0]$,
	and $\alpha\in(\tfrac12,1]$. Since part~(i) follows immediately from part~(ii)
	(for any $t_0>0$ we have $t_k\le t_0$ once $k$ is large enough), it suffices
	to prove part~(ii).
	
	Suppose for contradiction that there exist $\rho>0$ and $C_{\mathrm{H}}<\infty$
	such that every $w_0^{\delta,k}\in\Dat_m$ with
	$\norm{w_0^{\delta,k}}_{X^{\mu_0}}\le\rho$ admits a classical solution $w$ on
	$[0,t_k]$ satisfying \eqref{eq:Holder-short}, where $t_k$ is as in part~(ii).
	Choose an exponent $N>0$ as follows:
	\begin{itemize}[leftmargin=*]
		\item if $(\alpha,s)\ne(1,\mu_0)$ and $t_k=M\,k^{-1/2}\log k$ with
		$M>M_*(\alpha,s,\mu_0,\beta)$, fix $N$ satisfying
		\begin{equation}\label{eq:Nchoice}
			N>\frac{\mu_0-\tfrac12}{2\alpha-1}
			\qquad\text{and}\qquad
			\mu_0-s+(1-\alpha)N<\sqrt{1-\beta}\,M,
		\end{equation}
		which is possible by \eqref{eq:Mstar};
		\item if $(\alpha,s)=(1,\mu_0)$ and $t_k=\omega_k\,k^{-1/2}$ with
		$\omega_k\to+\infty$, fix any $N>\mu_0-\tfrac12$ (so
		\eqref{eq:Nchoice} holds in the first inequality, while
		$\mu_0-s+(1-\alpha)N=0$).
	\end{itemize}
	In both cases $N>\tfrac52>0$ since $\mu_0\ge3$ and $\alpha\in(\tfrac12,1]$.
	In the first case, set
	\begin{equation}\label{eq:Mcross}
		M_{\rm cross}(N):=\frac{\mu_0-s+(1-\alpha)N}{\sqrt{1-\beta}}.
	\end{equation}
	Then $M_{\rm cross}(N)\ge M_*(\alpha,s,\mu_0,\beta)$ for every admissible
	$N>(\mu_0-\tfrac12)/(2\alpha-1)$, with strict inequality when $\alpha<1$, and
	$M_*(\alpha,s,\mu_0,\beta)=\inf_N M_{\rm cross}(N)$; the second inequality
	in \eqref{eq:Nchoice} is precisely $M>M_{\rm cross}(N)$.
	
	Set $\delta_k:=k^{-N}$. For all sufficiently large $k\in\frac{2\pi}{L}\Z$,
	we have $\delta_k\le\delta_0$ and, by Lemma~\ref{lem:data}(ii),
	\[
	\norm{w_0^{\delta_k,k}}_{X^{\mu_0}}
	\le\delta_k+C\delta_k^2 k^{1-\mu_0}
	\le 2\delta_k\le\rho.
	\]
	By assumption, there exists a classical solution $w_k=(v_k^{\rm nl},H_k^{\rm nl},h_k^{\rm nl})$
	on $[0,t_k]$ with $w_k(0)=w_0^{\delta_k,k}$ satisfying
	\begin{equation}\label{eq:wk-hyp}
		\sup_{0\le t\le t_k}\norm{w_k(t)}_{X^s}
		\le C_{\mathrm{H}}\norm{w_0^{\delta_k,k}}_{X^{\mu_0}}^\alpha
		\le 2^\alpha C_{\mathrm{H}}\,\delta_k^\alpha.
	\end{equation}
	Since $s\ge2$, we also have
	$\sup_{0\le t\le t_k}\norm{w_k(t)}_{X^2}\le C_s'C_{\mathrm{H}}\,\delta_k^\alpha$,
	and Definition~\ref{def:classical} provides
	$\sup_{0\le t\le t_k}\norm{h_k^{\rm nl}(t)}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$.
	
	Now consider the scalar projection
	\[
	y_k(t):=\ipE{w_k(t)}{\psi_k^*},\qquad 0\le t\le t_k,
	\]
	where $\psi_k^*$ is the adjoint eigenmode of Lemma~\ref{lem:adjoint}. Since
	$w_k\in C([0,t_k];X^{\mu_0})\cap C^1([0,t_k];X^{\mu_0-1})$ solves
	$\partial_tw_k=\Lop w_k+\Fop(w_k)$ and $\psi_k^*$ is smooth and
	time-independent, we have $y_k\in C^1([0,t_k];\mathbb C)$, and
	Lemma~\ref{lem:adjoint}(ii) gives
	\[
	y_k'(t)=\ipE{\Lop w_k(t)}{\psi_k^*}+\ipE{\Fop(w_k(t))}{\psi_k^*}
	=\lambda_k y_k(t)+r_k(t),
	\]
	where $r_k(t):=\ipE{\Fop(w_k(t))}{\psi_k^*}-\ip{\Div v_k^{\rm nl}(t)}{\tilde P_k}$.
	Multiplying by $e^{-\lambda_k t}$ and integrating from $0$ to $t_k$ yields
	\begin{equation}\label{eq:duhamel-y}
		e^{-\lambda_k t_k}y_k(t_k)=y_k(0)+\int_0^{t_k}e^{-\lambda_k\tau}r_k(\tau)\,d\tau.
	\end{equation}
	We estimate the three terms in \eqref{eq:duhamel-y}:
	\begin{enumerate}[label={\rm (\arabic*)},leftmargin=*]
		\item \emph{Initial projection.} Writing
		$w_0^{\delta_k,k}=\delta_k\varphi_k+\varrho^{\delta_k,k}$,
		Lemma~\ref{lem:adjoint}(iii)--(iv) and Lemma~\ref{lem:data}(ii) give
		\[
		\abs{\delta_k\ipE{\varphi_k}{\psi_k^*}}\ge c_1\,\delta_k k^{-\mu_0},
		\qquad
		\abs{\ipE{\varrho^{\delta_k,k}}{\psi_k^*}}
		\le C_0\norm{\varrho^{\delta_k,k}}_{X^0}
		\le C\,\delta_k^2 k^{1-2\mu_0}.
		\]
		Since $\delta_k k^{1-\mu_0}\to0$, for all large $k$ we have
		$\abs{y_k(0)}\ge\tfrac34 c_1\,\delta_k k^{-\mu_0}$.
		\item \emph{Nonlinear remainder integral.} By Lemma~\ref{lem:structure}(ii)
		and Lemma~\ref{lem:adjoint}(iii), for every $\tau\in[0,t_k]$,
		\[
		\abs{r_k(\tau)}
		\le\norm{\Fop(w_k(\tau))}_{X^0}\norm{\psi_k^*}_{X^0}
		+\norm{\Div v_k^{\rm nl}(\tau)}_{L^2}\norm{\tilde P_k}_{L^2}
		\le C\norm{w_k(\tau)}_{X^2}^2
		\le C'C_{\mathrm{H}}^2\,\delta_k^{2\alpha}.
		\]
		Since $\operatorname{Re}\lambda_k=\sqrt{(1-\beta)k}\,(1+O(k^{-1}))>0$,
		\[
		\abs{\int_0^{t_k}e^{-\lambda_k\tau}r_k(\tau)\,d\tau}
		\le\frac{C'C_{\mathrm{H}}^2\,\delta_k^{2\alpha}}{\operatorname{Re}\lambda_k}
		\le C''C_{\mathrm{H}}^2\,k^{-1/2}\delta_k^{2\alpha}.
		\]
		Because $\delta_k=k^{-N}$ and $(2\alpha-1)N>\mu_0-\tfrac12$ by
		\eqref{eq:Nchoice}, the ratio
		\[
		\frac{k^{-1/2}\delta_k^{2\alpha}}{\delta_k k^{-\mu_0}}
		=k^{\mu_0-\frac12-(2\alpha-1)N}\longrightarrow0
		\qquad\text{as }k\to\infty.
		\]
		Hence, for all sufficiently large $k$, \eqref{eq:duhamel-y} gives
		\begin{equation}\label{eq:y-lower}
			\abs{y_k(t_k)}
			\ge\tfrac12 c_1\,\delta_k k^{-\mu_0}\,e^{(\operatorname{Re}\lambda_k)t_k}.
		\end{equation}
		\item \emph{Upper bound via $x_3$-duality.} By Lemma~\ref{lem:adjoint}(v)
		and \eqref{eq:wk-hyp},
		\begin{equation}\label{eq:y-upper}
			\abs{y_k(t_k)}
			\le C_0\,k^{-s}\norm{w_k(t_k)}_{X^s}
			\le 2^\alpha C_0 C_{\mathrm{H}}\,k^{-s}\delta_k^\alpha.
		\end{equation}
	\end{enumerate}
	Combining \eqref{eq:y-lower} and \eqref{eq:y-upper} and recalling
	$\delta_k=k^{-N}$ yields, for all sufficiently large $k$,
	\[
	e^{(\operatorname{Re}\lambda_k)t_k}
	\le C_3 C_{\mathrm{H}}\,k^{\mu_0-s}\delta_k^{\alpha-1}
	=C_3 C_{\mathrm{H}}\,k^{\mu_0-s+(1-\alpha)N}.
	\]
	Now examine the two regimes of part~(ii) (Figure~\ref{fig:exponents}):
	\begin{itemize}[leftmargin=*]
		\item if $(\alpha,s)\ne(1,\mu_0)$ and $t_k=M\,k^{-1/2}\log k$, then
		$(\operatorname{Re}\lambda_k)t_k=\sqrt{1-\beta}\,M\log k+O(k^{-1}\log k)$,
		so the left-hand side grows like $k^{\sqrt{1-\beta}\,M}$, contradicting
		the second inequality in \eqref{eq:Nchoice} as $k\to\infty$;
		\item if $(\alpha,s)=(1,\mu_0)$ and $t_k=\omega_k\,k^{-1/2}$, then the
		right-hand side is the constant $C_3 C_{\mathrm{H}}$, while
		$(\operatorname{Re}\lambda_k)t_k=\sqrt{1-\beta}\,\omega_k(1+O(k^{-1}))\to+\infty$,
		again a contradiction.
	\end{itemize}
	This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \fill[oiOrange!10] (3.15,0) rectangle (5.8,3.95);
  \fill[pattern=north east lines, pattern color=oiOrange!65]
      (3.15,0) rectangle (5.8,3.95);
  \draw[oiBlue, line width=1.3pt, ->] (0,0) -- (5.55,3.2976);
  \draw[oiVermil, line width=1.3pt, dashed] (0,1.872) -- (5.9,1.872);
  \draw[black, line width=0.8pt, dashdotted] (3.15,0) -- (3.15,3.9);
  \draw[black, line width=0.8pt, dashdotted] (2.35,0) -- (2.35,1.3963);
  \draw[->, black, line width=0.8pt] (0,0) -- (6.15,0) node[below right] {$M$};
  \draw[->, black, line width=0.8pt] (0,0) -- (0,4.5);
  \node[font=\scriptsize, anchor=east] at (-0.06,4.48) {$\varkappa$};
  \draw[fill=white, line width=0.9pt] (3.15,1.872) circle (0.065);
  \draw[fill=white, line width=0.9pt] (2.35,1.3963) circle (0.05);
  \node at (-0.16,-0.2) {$0$};
  \node[font=\scriptsize] at (2.35,-0.26) {$M_*$};
  \node[font=\scriptsize] at (3.55,-0.26) {$M_{\rm cross}(N)$};

  \draw[fill=white, draw=black!35, line width=0.4pt] (0.1,2.98) rectangle (4.45,4.32);
  \draw[oiBlue, line width=1.3pt] (0.22,3.94) -- (0.76,3.94);
  \node[anchor=west] at (0.84,3.94) {$\varkappa_{\rm lhs}(M)=\sqrt{1-\beta}\,M$};
  \draw[oiVermil, line width=1.3pt, dashed] (0.22,3.32) -- (0.76,3.32);
  \node[anchor=west] at (0.84,3.32) {$\varkappa_{\rm rhs}=\mu_0-s+(1-\alpha)N$};

  \node[align=center, font=\scriptsize] at (4.55,0.72)
      {contradiction\\ $M>M_{\rm cross}(N)$};
  \node[anchor=north, align=center, text width=6.2cm] at (2.95,-0.62)
      {$\sqrt{1-\beta}\,M_{\rm cross}(N)=\mu_0-s+(1-\alpha)N$\\[3pt]
       $M_*=\inf_N M_{\rm cross}(N)$, $\ (2\alpha-1)N>\mu_0-\tfrac12$};
  \node[font=\small\bfseries] at (2.95,5.12) {(a) Exponent balance at $t_k=Mk^{-1/2}\log k$};

  \begin{scope}[shift={(7.65,0)}]
    \fill[oiSky!16] (1.6,1.2) rectangle (3.2,4.4);
    \fill[pattern=dots, pattern color=black!55] (0,1.2) rectangle (1.6,4.4);
    \draw[->, black, line width=0.8pt] (0,0) -- (4.1,0) node[below right] {$\alpha$};
    \draw[->, black, line width=0.8pt] (0,0) -- (0,4.85);
    \node[font=\scriptsize, anchor=east] at (-0.06,4.83) {$s$};
    \draw[black, line width=0.9pt] (1.6,4.4) -- (3.2,4.4) -- (3.2,1.2) -- (1.6,1.2);
    \draw[oiVermil, line width=1.2pt, dashed] (1.6,0) -- (1.6,4.4);
    \node[font=\scriptsize, rotate=90, fill=white, inner sep=1.5pt] at (1.32,2.8) {$\alpha=\tfrac12$: $2\alpha=1$};
    \node[font=\footnotesize, align=center] at (2.4,2.8)
        {$\tfrac12<\alpha\le1$\\[3pt] $2\le s\le\mu_0$};
    \draw[black, thin] (-0.06,4.4) -- (0,4.4);
    \draw[black, thin] (-0.06,1.2) -- (0,1.2);
    \node[font=\scriptsize, anchor=east] at (-0.08,4.4) {$\mu_0$};
    \node[font=\scriptsize, anchor=east] at (-0.08,1.2) {$2$};
    \node[font=\scriptsize] at (-0.18,-0.2) {$0$};
    \node[font=\scriptsize] at (1.6,-0.26) {$\tfrac12$};
    \node[font=\scriptsize] at (3.2,-0.26) {$1$};
    \draw[fill=oiPurple, draw=black, line width=0.8pt] (3.11,4.31) rectangle (3.29,4.49);
    \node[font=\scriptsize, align=left, anchor=west] at (3.45,4.25)
        {$(1,\mu_0)$\\[1pt] $M_*=0$\\[1pt] $t_k=\omega_kk^{-1/2}$};
    \node[font=\small\bfseries] at (2.75,5.12) {(b) Parameter plane $(\alpha,s)$};
  \end{scope}
\end{tikzpicture}
\caption{Quantitative parameters in Theorem~\ref{thm:main}.
(a) Leading powers of $k$ on the two sides of the combined estimate
$e^{(\operatorname{Re}\lambda_k)t_k}\le C_3C_{\mathrm H}k^{\mu_0-s+(1-\alpha)N}$ derived
from \eqref{eq:y-lower}--\eqref{eq:y-upper} with $\delta_k=k^{-N}$ and
$t_k=Mk^{-1/2}\log k$: since
$(\operatorname{Re}\lambda_k)t_k=\sqrt{1-\beta}\,M\log k+O(k^{-1}\log k)$, the solid
line is $\varkappa_{\rm lhs}(M)=\sqrt{1-\beta}\,M$ and the dashed line is
$\varkappa_{\rm rhs}=\mu_0-s+(1-\alpha)N$. Under
$(2\alpha-1)N>\mu_0-\tfrac12$ the nonlinear remainder integral is of lower order;
the intersection of the two lines is
$M_{\rm cross}(N)=(\mu_0-s+(1-\alpha)N)/\sqrt{1-\beta}\ge M_*$, with strict
inequality for $\alpha<1$, and the hatched regime $M>M_{\rm cross}(N)$ yields
a contradiction. By \eqref{eq:Mcross},
$M_*=\inf_N M_{\rm cross}(N)$ over admissible $N$, so $M>M_*(\alpha,s,\mu_0,\beta)$
is exactly the condition for an admissible $N$ to exist. At
$(\alpha,s)=(1,\mu_0)$ one has $M_*=0$ and $\varkappa_{\rm rhs}=0$.
(b) Region in the $(\alpha,s)$ plane covered by Theorem~\ref{thm:main}: the region
$\tfrac12<\alpha\le1$, $2\le s\le\mu_0$ with solid top, right, and bottom sides, and
with the excluded threshold $\alpha=\tfrac12$ marked by the dashed left boundary.
Part~(i) applies on every
fixed $[0,t_0]$ throughout the rectangle, and part~(ii) applies on shrinking
intervals $t_k=Mk^{-1/2}\log k$ for $M>M_*$. The square marker $(1,\mu_0)$ is the
Lipschitz endpoint where $t_k=\omega_kk^{-1/2}$ for any sequence $\omega_k\to+\infty$
with $\omega_k=o(k^{1/2})$.}
\label{fig:exponents}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:nolip}]
	A map $S$ as in Corollary~\ref{cor:nolip} would provide the solutions
	required in Theorem~\ref{thm:main}(i), and any $\alpha$-H\"older selection
	on $\{0\}\cup(\Dat\cap\{\norm{w_0}_{X^{\mu_0}}\le\rho\})$ would restrict to
	one on $\{0\}\cup(\Dat_m\cap\{\norm{w_0}_{X^{\mu_0}}\le\rho\})$. In
	particular, Fr\'echet differentiability at $w_0=0$ would imply a local
	Lipschitz ($\alpha=1$) bound at $0$.
\end{proof}

\section{Linearization limit at fixed wavenumber (\texorpdfstring{$\alpha=1$}{alpha=1})}\label{s:limit}

In this section we prove Corollary~\ref{cor:quant}. At the Lipschitz endpoint
$\alpha=1$, the endpoint $X^2\to X^0$ estimate of Lemma~\ref{lem:structure}(ii)
suffices for all real $s\ge2$ (via interpolation and weak lower
semicontinuity), together with modewise energy uniqueness for the linearized
problem.

\begin{lemma}[Modewise energy uniqueness]\label{lem:uniq}
	Let $T>0$ and let $u=(v,H,h)\in C([0,T];X^1)\cap C^1([0,T];X^0)$ solve
	$\partial_tu=\Lop u$, with $\Div v=0$ and $u(0)=0$. Then $u\equiv0$ on
	$[0,T]$.
\end{lemma}

\begin{proof}
	\emph{Step 1: modes.} By Lemma~\ref{lem:structure}(i), $\Lop$ commutes with
	every $T_{\alpha,c}$ and hence with every $\Pi_{\ell,j}$; each
	$u_{\ell,j}:=\Pi_{\ell,j}u$ is a complex solution with the same regularity,
	$\Div v_{\ell,j}=0$, and $u_{\ell,j}(0)=0$. Its pressure
	$P_{\ell,j}=\Pi_{\ell,j}\Pop[u]\in C([0,T];H^1)$ satisfies
	$P_{\ell,j}|_\Gamma=-(1-\beta)h_{\ell,j}$. By Peter--Weyl (Fourier
	expansion in $(\theta,x_3)$), $u=\sum_{\ell,j}u_{\ell,j}$ in $L^2$, so it
	suffices to show $u_{\ell,j}\equiv0$.
	
	\emph{Step 2: energy identity.} Put
	$\mathcal E=\tfrac12\bigl(\norm{v}_{L^2}^2+\norm{H}_{L^2}^2+(1-\beta)\norm{h}_{L^2(\Gamma)}^2\bigr)$
	for $u=u_{\ell,j}$; it is $C^1$ in $t$ because $u\in C^1([0,T];X^0)$. Since
	$0<\beta<1$, this energy is positive definite. Pair \eqref{eq:lin-mom} with
	$v$, \eqref{eq:lin-ind} with $H$, and the kinematic equation in
	\eqref{eq:lin-bc} with $(1-\beta)h$. Then
	\begin{itemize}[leftmargin=*]
		\item $\operatorname{Re}\ip{\partial_\theta v}{v}
		=\operatorname{Re}\ip{\partial_\theta H}{H}
		=\operatorname{Re}\ip{\partial_\theta h}{h}_\Gamma=0$;
		\item $\operatorname{Re}\ip{Jv}{v}=\operatorname{Re}\ip{JH}{H}=0$;
		\item $b\operatorname{Re}\bigl(\ip{\partial_\theta H}{v}+\ip{\partial_\theta v}{H}\bigr)=0$,
		because periodic integration by parts makes $\partial_\theta$ skew-adjoint;
		\item $\operatorname{Re}\ip{bJH}{v}-\operatorname{Re}\ip{bJv}{H}
		=2b\operatorname{Re}\ip{JH}{v}$, since $J^{\mathsf T}=-J$ and $\ip{\cdot}{\cdot}$
		is conjugate-linear in its second argument;
		\item since $\Div v=0$ and $P\in H^1$,
		$-\operatorname{Re}\ip{\nabla P}{v}
		=-\operatorname{Re}\int_\Gamma P\,\bar v_r\,dS
		=(1-\beta)\operatorname{Re}\int_\Gamma \bar h\,v_r\,dS$.
	\end{itemize}
	Hence
	\begin{equation}\label{eq:energy}
		\frac{d\mathcal E}{dt}=2(1-\beta)\operatorname{Re}\int_\Gamma\bar h\,v_r\,dS
		+2b\operatorname{Re}\ip{JH}{v}.
	\end{equation}
	
	\emph{Step 3: Dirichlet-to-Neumann bound.} Let $\Psi$ be the harmonic
	extension of $h=h_{\ell,j}$; then
	$\norm{\nabla\Psi}_{L^2}^2=d_{\ell,j}\norm{h}_{L^2(\Gamma)}^2$, where
	$d_{\ell,j}$ is the Dirichlet-to-Neumann eigenvalue of the mode. Since
	$\Div v=0$ and $v\in H^1$,
	\[
	\Bigl|\int_\Gamma\bar h\,v_r\,dS\Bigr|
	=\Bigl|\int_\Omega\nabla\bar\Psi\cdot v\,dx\Bigr|
	\le\sqrt{d_{\ell,j}}\,\norm{h}_{L^2(\Gamma)}\norm{v}_{L^2}.
	\]
	With Young's inequality, \eqref{eq:energy} gives
	$\frac{d\mathcal E}{dt}\le4\kappa_{\ell,j}\mathcal E$, where
	$\kappa_{\ell,j}=\sqrt{(1-\beta)d_{\ell,j}}+\abs b<\infty$. Since
	$\mathcal E(0)=0$, Gronwall's inequality gives $\mathcal E\equiv0$.
\end{proof}

\begin{proposition}[Linearization limit at fixed $k$]\label{prop:limit}
	Let $s\ge2$ be a real number, $k\ge k_0$, and $M<\infty$. Let
	$\delta_n\downarrow0$ and let $w_n$ be classical solutions on $[0,t_0]$ with
	$w_n(0)=w_0^{\delta_n,k}$ as in Lemma~\ref{lem:data} and
	\[
	\sup_{0\le t\le t_0}\norm{w_n(t)}_{X^s}\le M\delta_n.
	\]
	Then $u_n:=w_n/\delta_n\to u_k$ in $C([0,t_0];X^\sigma)$ for every real
	$\sigma<s$, and $\sup_{0\le t\le t_0}\norm{u_k(t)}_{X^s}\le M$.
\end{proposition}

\begin{proof}
	\emph{Step 1: time derivative and equicontinuity.} Since $s\ge2$, there is a
	constant $C_s'>0$ such that
	$\sup_{0\le t\le t_0}\norm{w_n(t)}_{X^2}\le C_s'M\delta_n$, while
	Definition~\ref{def:classical} provides
	$\sup_t\norm{h_n(t)}_{W^{1,\infty}(\Gamma)}\le\eta_\phi$. Thus
	Lemma~\ref{lem:structure}(i)--(ii) applies to every $w_n(t)$. From
	\eqref{eq:NL}, $\partial_tu_n=\Lop u_n+\delta_n^{-1}\Fop(\delta_nu_n)$, so
	using $\Lop\colon X^2\to X^1\hookrightarrow X^0$ and \eqref{eq:quad2},
	\[
	\norm{\partial_tu_n(t)}_{X^0}\le C M+C\delta_n M^2.
	\]
	Hence $\{u_n\}$ is equi-Lipschitz from $[0,t_0]$ into $X^0$, while
	$\sup_{n,t}\norm{u_n(t)}_{X^2}\le C_s'M$. By interpolation,
	\[
	\norm{u_n(t)-u_n(t')}_{X^1}
	\le C\norm{u_n(t)-u_n(t')}_{X^0}^{1/2}\norm{u_n(t)-u_n(t')}_{X^2}^{1/2}
	\le C_M|t-t'|^{1/2},
	\]
	so $\{u_n\}$ is equicontinuous in $X^1$.
	
	\emph{Step 2: compactness.} For each $t\in[0,t_0]$, $\{u_n(t)\}$ is bounded
	in $X^2$ and therefore relatively compact in $X^1$ by Rellich's theorem
	(applied separately on $\Omega$ and $\Gamma$). Arzel\`a--Ascoli yields a
	subsequence converging in $C([0,t_0];X^1)$ to some $u$. Since
	$\sup_{n,t}\norm{u_n(t)}_{X^s}\le M$, for each $t\in[0,t_0]$ we have
	$u_n(t)\rightharpoonup u(t)$ weakly in the Hilbert space $X^s$, and hence
	\begin{equation}\label{eq:lsc}
		\norm{u(t)}_{X^s}\le\liminf_n\norm{u_n(t)}_{X^s}\le M,\qquad 0\le t\le t_0.
	\end{equation}
	Moreover, for any real $\sigma\in[1,s)$, interpolation between $X^1$ and
	$X^s$ gives
	$\norm{u_n(t)-u(t)}_{X^\sigma}\le C\norm{u_n(t)-u(t)}_{X^1}^\theta(2M)^{1-\theta}\to0$
	uniformly on $[0,t_0]$, where $\theta=(s-\sigma)/(s-1)>0$.
	
	\emph{Step 3: the limit solves the linear problem.} Since each classical
	solution is $C^1$ into $X^{\mu_0-1}\subset X^0$, we have in $X^0$:
	\[
	u_n(t)=u_n(0)+\int_0^t\Bigl(\Lop u_n+\delta_n^{-1}\Fop(\delta_nu_n)\Bigr)d\tau.
	\]
	By Lemma~\ref{lem:data}(ii),
	$u_n(0)=\varphi_k+\delta_n^{-1}\varrho^{\delta_n,k}\to\varphi_k$ in $X^{\mu_0}$.
	By Lemma~\ref{lem:structure}(i) at $\sigma=1$,
	$\int_0^t\Lop u_n\,d\tau\to\int_0^t\Lop u\,d\tau$ in $X^0$ uniformly in $t$.
	By \eqref{eq:quad2},
	$\norm{\delta_n^{-1}\Fop(\delta_nu_n)}_{X^0}\le C\delta_nM^2\to0$. Passing to
	the limit in $X^0$ gives
	\[
	u(t)=\varphi_k+\int_0^t\Lop u\,d\tau,
	\qquad
	u\in C([0,t_0];X^1)\cap C^1([0,t_0];X^0).
	\]
	By \eqref{eq:div2} in Lemma~\ref{lem:structure}(ii),
	$\norm{\Div(v_n/\delta_n)}_{L^2}+\norm{\Div(H_n/\delta_n)}_{L^2}\le C\delta_nM^2\to0$;
	since $u_n\to u$ in $C([0,t_0];X^1)$, we conclude that $\Div v=\Div H=0$.
	(Passing the magnetic tangency condition
	$(\mathbb P_{h_n}(H_n/\delta_n))\cdot e_r=b(1+h_n)\partial_\theta(h_n/\delta_n)$
	to the limit in $C([0,t_0];L^2(\Gamma))$ via \eqref{eq:piola-normal},
	$H_n/\delta_n\to H$ in $C([0,t_0];H^{1/2}(\Gamma))\hookrightarrow C([0,t_0];L^4(\Gamma))$,
	and, by Lemma~\ref{lem:data}(ii) with $\varrho^{\delta_n,k}_h=0$ and
	$\norm{\varphi_k}_{X^{\mu_0}}=1$, $\norm{h_n}_{H^{\mu_0}(\Gamma)}\le\delta_n$,
	whence $\norm{h_n}_{L^\infty(\Gamma)}\le C\norm{h_n}_{H^{3/2}(\Gamma)}\le C\delta_n$
	and $\norm{\nabla_\Gamma h_n}_{L^4(\Gamma)}\le C\norm{h_n}_{H^2(\Gamma)}\le C\delta_n$
	by (T1) and $\mu_0\ge3$, likewise yields $H\cdot e_r=b\,\partial_\theta h$ on $\Gamma$.)
	
	\emph{Step 4: identification.} The smooth solution $u_k$ of
	Remark~\ref{rem:normalize} lies in the same class with the same datum.
	Applying Lemma~\ref{lem:uniq} to $u-u_k$ gives $u=u_k$. Since every
	subsequence has a further subsequence converging to $u_k$, the full sequence
	converges to $u_k$ in $C([0,t_0];X^\sigma)$ for every $\sigma<s$, and
	\eqref{eq:lsc} yields $\sup_t\norm{u_k(t)}_{X^s}\le M$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:quant}]
	Applying Proposition~\ref{prop:limit} to the given sequence gives the stated
	convergence and $\sup_{0\le t\le t_0}\norm{u_k(t)}_{X^s}\le M$. Evaluating
	\eqref{eq:exactgrowth} at $t=t_0$ and using the lower bound in
	\eqref{eq:phiscale} (with $\norm{\varphi_k}_{X^{\mu_0}}=1$ when $s=\mu_0$)
	completes the proof.
\end{proof}

\section{The axisymmetric reduction and physical mechanisms}\label{s:reduction}

Theorem~\ref{thm:main} treats all fixed angular modes $m\in\Z_{\ge0}$
uniformly, yet the physical nature of the instability differs sharply between
$m=0$ and $m\ge1$. For $m\ge1$, Remark~\ref{rem:magmodes} shows that the
perturbation is genuinely magnetic ($H^{\rm p}\ne0$) and activates the
nonlinear magnetic-tangency constraint and Neumann correction $\tilde q^\delta$
in Lemma~\ref{lem:data}. By contrast, the axisymmetric sector $m=0$ is purely
hydrodynamic, with the background magnetic field entering solely through the
reduced Taylor coefficient $-(1-\beta)$.

\begin{proposition}[The reduction for \texorpdfstring{$m=0$}{m=0}]\label{prop:m0}
	Let $m=0$ and let $s\ge2$ be real (with $\check P[w]$ understood in the
	variational sense of Lemma~\ref{lem:structure}(ii)). Then the eigenmode
	$u_k$ of Remark~\ref{rem:normalize} is hydrodynamic, $H_k=0$, its elevation
	is $\theta$-independent, and the compatible datum \eqref{eq:datum} has
	vanishing magnetic component. Moreover, on the subspace
	\[
	\mathcal S_{\rm axi}:=\bigl\{w=(v,0,h)\in X^s : \partial_\theta v=Jv,\ \partial_\theta h=0,\ \norm{h}_{W^{1,\infty}(\Gamma)}\le\eta_\phi\bigr\},
	\]
	the pulled-back system \eqref{eq:NL} coincides with the axisymmetric
	perturbation system for incompressible free-boundary Euler flow with fixed
	body force $-\beta x_h$, about $u_0=x^\perp$, and Taylor coefficient
	$-(1-\beta)$. The magnetic terms of $\Lop$ and of $\Fop$ vanish, the base
	pressure enters through the boundary datum $-(1-\beta)(h+\tfrac12h^2)$, and
	the remaining terms are those of the forced Euler problem in the same
	Eulerian normalization.
\end{proposition}

\begin{proof}
	The first two assertions are Remark~\ref{rem:magmodes} and Step~5 of the
	proof of Lemma~\ref{lem:data}. For the third, restrict
	\eqref{eq:Nv}--\eqref{eq:Nh} to $\mathcal S_{\rm axi}$: since $H=0$, the
	magnetic terms in \eqref{eq:Nv} and all terms in \eqref{eq:NH} involving $H$
	vanish; moreover, in \eqref{eq:NH} we have $-bJv+b\,\partial_\theta v=0$ by
	$\partial_\theta v=Jv$ and $-b(\partial_\theta\psi)D_hv=0$ because
	$\partial_\theta\psi=E(\partial_\theta h)=0$, so $\Nop_H(w)=0$ identically
	on $\mathcal S_{\rm axi}$. What remains is
	$\partial_tv+2Jv+(v\cdot\nabla_g)v+\nabla_g\check P=E(K)D_hv$ with
	$\partial_th=K(w)$, the pressure solving \eqref{eq:Pcheck} with
	$A=J_hG^{-1}G^{-\mathsf T}$ and Dirichlet datum $-(1-\beta)(h+\tfrac12h^2)$.
	This is the perturbation form of the forced Euler system with body force
	$-\beta x_h$, pulled back by the same flattening. Indeed,
	$(u_0\cdot\nabla)u_0+\nabla P_0=-\beta x_h$, so subtracting the steady
	equation removes the force from the perturbation equation. The Taylor
	coefficient is $-(1-\beta)$ because $P_0$ carries the factor $1-\beta$.
	Outside the standing range $0<\beta<1$, setting $\beta=0$ in the same
	computation recovers the rotating free-boundary Euler problem with Taylor
	coefficient $-1$ (see \cite{EulerDraft}).
\end{proof}

\bigskip
\noindent\textbf{Acknowledgment}
The author's research was partially supported by the National Natural Science
Foundation of China (NSFC) under Grant No.~12171460 and the CAS Project for
Young Scientists in Basic Research under Grant No.~YSBR-031.

\medskip
\noindent
\textbf{Data availability statement} There are no data associated with this article.

\medskip
\noindent
\textbf{Conflict of interest} The author declares that he has no conflict of interest.

\medskip
\noindent
\textbf{Disclosure on AI Use} 
The author used AI tools to assist with checking estimates, editing the manuscript, and writing the TikZ code for the three schematic figures. After using these tools, the author reviewed and edited the content as needed and takes full responsibility for the content of the article.


\end{document}